\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable,microtype,tikz,mathrsfs}
\usepackage[margin=25mm,top=25mm,bottom=27mm]{geometry}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue!55!black,pdftitle={A uniform extension of the moment-level maximality results of Banica and Palcoux},pdfauthor={J.P. McCarthy (Prompter and Director)},pdfsubject={Wholly AI-produced mathematical investigation; moment-nine-2026.12.09-r5}]{hyperref}
\usetikzlibrary{calc,arrows.meta,positioning}
\usepackage{aliascnt}
\usepackage[nameinlink,noabbrev]{cleveref}
\microtypesetup{expansion=false}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{thmx}{Theorem}

\newaliascnt{definition}{theorem}

\aliascntresetthe{definition}
\crefname{definition}{definition}{definitions}
\Crefname{definition}{Definition}{Definitions}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\newaliascnt{prop}{theorem}
\newtheorem{prop}[prop]{Proposition}
\aliascntresetthe{prop}
\crefname{prop}{proposition}{propositions}
\Crefname{prop}{Proposition}{Propositions}
\newaliascnt{cor}{theorem}
\newtheorem{cor}[cor]{Corollary}
\aliascntresetthe{cor}
\crefname{cor}{corollary}{corollaries}
\Crefname{cor}{Corollary}{Corollaries}
\theoremstyle{definition}
\newaliascnt{example}{theorem}
\newtheorem{example}[example]{Example}
\aliascntresetthe{example}
\crefname{example}{example}{examples}
\Crefname{example}{Example}{Examples}
\newaliascnt{remark}{theorem}

\aliascntresetthe{remark}
\crefname{remark}{remark}{remarks}
\Crefname{remark}{Remark}{Remarks}
\newcommand{\NC}{\mathcal{NC}}

\newcommand{\GG}{\mathbb G}
\newcommand{\PP}{\mathcal P}
\newcommand{\CC}{\mathcal C}
\newcommand{\HH}{\mathcal H}
\newcommand{\homc}[3]{\operatorname{hom}_{#1}(#2,#3)}
\newcommand{\fix}{\operatorname{Fix}}

\newcommand{\id}{\operatorname{id}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\pr}{\mathbb P}
\newcommand{\ee}{\mathbb E}
\newcommand{\rr}{\mathbb R}
\newcommand{\cc}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\fall}[2]{(#1)_{\underline{#2}}}
\newcommand{\word}[1]{\mathtt{#1}}
\newcommand{\alg}[1]{\nolinkurl{#1}}

\DeclareMathOperator{\Sym}{Sym}

\numberwithin{equation}{section}
\title[Uniform moment-level maximality]{A uniform extension of the moment-level maximality results of Banica and Palcoux}
\author[J.P. McCarthy (Prompter and Director)]{J.P. McCarthy (Prompter and Director)}
\address{Department of Mathematics, Munster Technological University, Cork, Ireland}

\thanks{The manuscript, mathematical developments beyond cited inputs, programs and computational checks were produced by ChatGPT (OpenAI) under the prompting and direction of J.P. McCarthy. The contributor supplied the problem, context and editorial guidance, did not write the manuscript, has not independently verified the new arguments or computations, and does not claim to understand the entire proof. This is a non-peer-reviewed experimental mathematical contribution.}
\date{9 December 2026}
\begin{document}
\begin{abstract}
This paper presents a wholly AI-produced investigation of maximality at moment level nine for quantum permutation groups, carried out under the prompting and direction of J.P. McCarthy. The mathematical developments beyond cited inputs, programs, computational checks and manuscript were generated by AI. The contributor's reading concerned presentation and conventions; the new arguments and computations have not been independently verified by the contributor. This non-peer-reviewed work is an experimental mathematical contribution.

Starting from the established moment-six theorem, the argument proves that every compact quantum group $S_N\lneq\GG\leq S_N^+$ has the non-crossing intertwiner spaces through total degree nine, for every integer $N\geq6$, and hence the corresponding fixed-vector spaces and Haar moments. It extends the contraction and character methods of Claude and Teo Banica, who established uniform degree-seven agreement and further eighth- and ninth-moment results at specified parameters. The overlap with S\'ebastien Palcoux's seven-point, degree-eight theorem is explained under its fusion-category hypotheses. Polynomial contraction equations handle seven and eight; reduced operators, counting and exact finite matrix calculations handle nine. The exceptional parameters are treated using realisable equality patterns and intrinsic output functionals. A worked six-point calculation develops the final closure step, its positive scaling and both error estimates.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\section{Introduction}

The classical permutation group $S_N$ is a quantum subgroup of Wang's quantum permutation group $S_N^+$ \cite[Theorem 3.1]{Wang}. The Maximality Conjecture asks whether
\[
                        S_N\lneq\GG\leq S_N^+
                   \quad\Longrightarrow\quad \GG=S_N^+.
\]
It was formulated by Banica and Bichon in \cite[Conjecture 12.1]{BB}. Their classification of quantum groups on four points proves it at $N=4$; Banica's later work proves it at $N=5$ \cite[Theorem 7.10]{Banica}. For $N\leq3$ the two endpoints coincide. The question for arbitrary $N$ is open.

The Tannaka--Krein approach replaces a quantum subgroup by its spaces of intertwiners. Inclusions reverse direction. Thus an intermediate quantum group gives
\[
                            \NC\leq\CC\leq\PP,
\]
where the two endpoints are the concrete spans of the non-crossing and all partition maps at parameter $N$. The partition calculus was developed in particular by Banica--Collins and Banica--Speicher \cite{BC,BS}. An individual crossing partition, together with the non-crossing operations, generates the classical endpoint. Consequently there is no intermediate easy quantum group; see \cite[Lemmas 6.3--6.4 and Theorem 6.5]{BCS}. The difficulty is that an intermediate Tannaka--Krein dual could contain linear combinations of crossing partitions without containing the separate terms.

There are two ways of measuring this difficulty. Banica's \emph{easiness level} measures the number of partition maps allowed in a generating linear combination \cite[Section 2]{Banica}. The \emph{moment level} of \cite{McC} fixes the number of tensor legs, allowing arbitrary linear combinations at that degree. These are different restrictions. Banica established maximality at easiness level two \cite[Proposition 8.3]{Banica}; McCarthy establishes easiness level three and moment level six in \cite[Theorems A and 7.10]{McC}. The latter is the starting point here.

The lower moment results also have a history independent of the present calculation. The fourth-moment analysis in \cite{McC4} should be read with its correction \cite{McC4cor}. Freslon's unpublished 2025 talk notes record the Freslon--Speicher argument giving moment-five agreement, using a reduction of singleton blocks \cite[Lemma 3.4 and the discussion following Remark 3.6]{FreslonNotes}; the argument is reproduced in \cite[Appendix A]{McC}.

The main methodological predecessor is the work of Claude and Teo Banica, published under the byline Claude and Teo \cite{CT}. Their first-new-vector constraints, two-copy contractions, cyclic rotation and conjugate-linear reflection provide the methods developed here. Their Theorem 9.5 establishes degree-seven agreement for every $N\geq6$. Their degree-eight analysis includes a half-turn result for $7\leq N\leq37$ (Theorem 9.9) and computational agreement for $8\leq N\leq37$ (Corollary 9.13). Their Theorem 9.24 reports a numerical ninth-moment result at
\[
                       N\in\{9,10,11,12,13,17,19,23\}.
\]
The extension here supplies uniform parameter coverage through exact calculations, including the exceptional parameters where the partition vectors are linearly dependent.

S\'ebastien Palcoux's subsequent seven-point, degree-eight theorem \cite[Proposition 11.7]{Palcoux} supplies an overlapping result. Its fusion-category hypotheses are specified below. Section~\ref{sec:palcouxcomparison} compares its treatment of the exceptional partition relation with the equality-pattern proof here.

The notation and Tannaka--Krein operations follow \cite[Section 4]{McC}. The contribution is an incremental extension of the contraction and character programme through nine, uniform in $N$.

\subsection{The results}
For a Tannaka--Krein dual $\NC\leq\CC\leq\PP$, the spaces
\[
 \homc{\NC}{0}{k}\subseteq\homc{\CC}{0}{k}\subseteq\homc{\PP}{0}{k}
\]
are subspaces of $(\cc^N)^{\otimes k}$. Here $C_k=\frac1{k+1}\binom{2k}{k}$ is the $k$th Catalan number.

\begin{thmx}\label{thm:A}
Let $N\geq6$, let $S_N\lneq\GG\leq S_N^+$, and let $\CC$ be its Tannaka--Krein dual. For $a,b\in\mathbb N_0$ with $a+b\leq9$,\[\homc{\CC}{a}{b}=\homc{\NC}{a}{b}.\]In particular,
\[
              \fix(u^{\otimes k})=\homc{\CC}{0}{k}=\homc{\NC}{0}{k}\qquad(0\leq k\leq9).
\]
In particular, for $\chi=\sum_i u_{ii}$,
\[
                 h_{\GG}(\chi^k)=C_k\qquad(0\leq k\leq9).
\]
All individual Haar monomial moments of these degrees agree with those of $S_N^+$.
\end{thmx}
At degrees seven, eight and nine the dimensions are respectively $429$, $1430$ and $4862$.

\subsection{The induction and its finite stages}
The induction is formulated for Tannaka--Krein duals.
\begin{theorem}\label{thm:extension}
Let $N\geq6$ and let $\NC\leq\CC\leq\PP$ be a Tannaka--Krein dual. Suppose that $\homc{\CC}{0}{j}=\homc{\NC}{0}{j}$ for $0\leq j\leq6$. Then these equalities hold for $0\leq j\leq9$.
\end{theorem}
Theorem~\ref{thm:A} follows from \cite[Theorem 7.10]{McC}, the induction below, and bending intertwiners to fixed vectors. At a \emph{first new moment} $k$, subtraction of the orthogonal projection onto $\homc{\NC}{0}{k}$ supplies a nonzero vector in its orthogonal complement inside $\homc{\CC}{0}{k}$. Singleton cappings and neighbouring merges annihilate that vector by the already established lower degrees.

The first two induction steps have the following dependencies.
\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.18\textwidth}>{\raggedright\arraybackslash}p{.32\textwidth}>{\raggedright\arraybackslash}p{.43\textwidth}@{}}\toprule
Step&Conclusion&Uses and method\\\midrule
Section~\ref{sec:seven}&Agreement through seven, $N\geq6$&Moment-six theorem; lower contractions, polynomial identity and nonzero minor; missing-pattern relation at $N=6$.\\[3pt]
Propositions~\ref{prop:eightnontrivial}, \ref{prop:eightsmallnontrivial}&Nontrivial eighth characters vanish, $N\geq6$&Agreement through seven; contraction to seven; exact rank and positive forms, including input and output quotients.\\[3pt]
Proposition~\ref{prop:eightfixed}&Fixed eighth character vanishes, $N\geq6$&Previous row; rotation differences of current-degree outputs, then a positive form.\\\bottomrule
\end{tabular}
\end{center}

The ninth-degree steps all use agreement through eight. The additional dependencies are displayed below.
\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.13\textwidth}>{\raggedright\arraybackslash}p{.21\textwidth}>{\raggedright\arraybackslash}p{.27\textwidth}>{\raggedright\arraybackslash}p{.31\textwidth}@{}}\toprule
$N$&Conclusion&Method&Uses\\\midrule
$N\geq38$&Prop.~\ref{prop:tail9}: $X_9=0$&Odd-cycle counting&Reduced-operator identity, Lemma~\ref{lem:reduced}.\\[3pt]
$37$&Prop.~\ref{prop:boundary9}: $X_9=0$&Sharper rational bound&Same identity and collision estimates.\\[3pt]
$14,\ldots,36$&Prop.~\ref{prop:collision}: $X_9=0$&Full $307$-coordinate collision form&The counting inequality and exact Gram matrices.\\[3pt]
$11,12,13$&Prop.~\ref{prop:fullfour}: $X_9=0$&Full four-leg positive forms&Reduced operators; projection columns, Prop.~\ref{prop:projection}.\\[3pt]
$9,10$&Prop.~\ref{prop:char910}: $X_9=0$&Four-leg forms in all characters&Same projection construction; real-form bases.\\[3pt]
$8$&Prop.~\ref{prop:char8}: $X_9=0$&Four-leg and eight-output forms&Input relations and intrinsic output tests, Lemma~\ref{lem:quotient}.\\[3pt]
$7$&Prop.~\ref{prop:char7}: $X_9=0$&Combined character forms&Both quotient constructions.\\[3pt]
$6$&Prop.~\ref{prop:char6}: characters $0,\pm2,\pm4$ vanish&Initial four-leg and eight-output forms&All input relations and fifty intrinsic tests.\\[3pt]
$6$&Prop.~\ref{prop:last6}: characters $\pm1,\pm3$ vanish&Nine-output tests and positive forms&Previous row; excluded output pairs $\pm2,\pm4$, Lemma~\ref{lem:sixclosure}.\\\bottomrule
\end{tabular}
\end{center}
Here $X_9=\homc{\CC}{0}{9}\ominus\homc{\NC}{0}{9}$; Section~\ref{sec:coords} develops the coordinate model. The finite matrices are constructed from tensor equations. Integer weights select combinations whose positivity or rank is checked exactly. Appendices~\ref{sec:arithmetic} and \ref{sec:record} identify the data and execution evidence. Polynomial sign calculations cover the infinite ranges at degrees seven and eight, with separate checks of every finite initial parameter.

At nine, the reduced-operator identity controls collision probabilities and gives the large-$N$ bound. The full collision form retains correlations, and four-leg measurements use further matrix entries. At the smallest parameters the equality-pattern relations and endpoint contractions supply additional equations. Section~\ref{sec:worked6} develops the last six-point calculation from those equations to its positive lower bound.

\section{Tannaka--Krein duals, partitions and Haar projections}\label{sec:concrete}

\subsection{The quantum group and its Tannaka--Krein dual}
Put $H=\cc^N$, with its standard orthonormal basis $e_1,\ldots,e_N$ and inner product linear in the second variable. Wang's algebra $C(S_N^+)$ is universally generated by the entries of a magic unitary $u=(u_{ij})$: each entry is a projection, and the projections in each row and column sum to one. Its coproduct is
\[
                      \Delta(u_{ij})=\sum_a u_{ia}\otimes u_{aj}.
\]
This is a compact matrix quantum group of Kac type \cite[Theorem 3.1]{Wang}, in the framework of Woronowicz \cite{Woronowicz}. Imposing commutativity gives $C(S_N)$.

For $\GG\leq S_N^+$, denote the quotient fundamental matrix again by $u$. Its tensor powers have entries
\[
 (u^{\otimes k})_{\mathbf i,\mathbf j}
        =u_{i_1j_1}\cdots u_{i_kj_k}.
\]
Following \cite[Section 4.1]{McC}, the \emph{Tannaka--Krein dual} $\CC_{\GG}$ consists of the spaces
\[
 \homc{\CC_{\GG}}{k}{l}
  =\operatorname{hom}(u^{\otimes k},u^{\otimes l})
  =\{T:H^{\otimes k}\to H^{\otimes l}:Tu^{\otimes k}=u^{\otimes l}T\}.
\]
The matrix entries of $T$ are complex scalars. These spaces contain identities, are closed under tensor products, composition and adjoints, and contain the cup $R(1)=\sum_a e_a\otimes e_a$ and its adjoint. Conversely, a family of complex linear spaces with these properties reconstructs an orthogonal compact quantum group whose Tannaka--Krein dual is the prescribed family \cite[Theorem 1.1]{Malacarne}.

\subsection{Partition maps}
Let $P(k,l)$ be the set of partitions with $k$ upper/input points and $l$ lower/output points. Label the upper points by $j_1,\ldots,j_k$ and the lower points by $i_1,\ldots,i_l$, each row from left to right. At parameter $N$, the partition map is the matrix
\[
 [T_p]_{(i_1,\ldots,i_l),(j_1,\ldots,j_k)}
                         =\delta_p(\mathbf i,\mathbf j),
\]
where $\delta_p(\mathbf i,\mathbf j)=1$ precisely when the labels within each block of $p$ agree, and is zero otherwise. For $p\in P(0,k)=P(k)$, the column $T_p$ is denoted by $\xi_p$, or by $T_p(1)$ under the identification with $H^{\otimes k}$. The boundary of a two-row partition traverses the two rows in opposite directions.

The partition-map identities are recalled in \cite[Proposition 4.3]{McC}; see also \cite{BS}. In particular, composition of conformable maps gives $T_pT_q=N^{c(p,q)}T_{p\circ q}$, where $c(p,q)$ is the number of closed middle components. The all-partition and non-crossing spans give the Tannaka--Krein duals $\PP$ and $\NC$ of $S_N$ and $S_N^+$, respectively \cite[Proposition 2.1]{BC}. Consequently
\[
 \homc{\NC}{0}{k}\subseteq\homc{\CC_{\GG}}{0}{k}
                              \subseteq\homc{\PP}{0}{k}
\]
for $S_N\leq\GG\leq S_N^+$.

A one-row partition is encoded by a word whose equal digits designate the same block. Digits are assigned in order of first occurrence, beginning at $0$; each subsequent digit is at most one more than the maximum preceding digit. For example,
\[
 \word{0101}=\{\{1,3\},\{2,4\}\},\qquad
 \word{0011}=\{\{1,2\},\{3,4\}\},
\]
and $\word{001102}=\{\{1,2,5\},\{3,4\},\{6\}\}$. Their diagrams are
\[
 \underbrace{\begin{tikzpicture}[x=2.7mm,y=2.7mm,baseline=0pt,line width=.35pt]\draw (0,0)--(0,.40)--(2,.40)--(2,0);\draw (1,0)--(1,.80)--(3,.80)--(3,0);\end{tikzpicture}}_{\word{0101}}
 \qquad
 \underbrace{\begin{tikzpicture}[x=2.7mm,y=2.7mm,baseline=0pt,line width=.35pt]\draw (0,0)--(0,.60)--(1,.60)--(1,0);\draw (2,0)--(2,.60)--(3,.60)--(3,0);\end{tikzpicture}}_{\word{0011}}
 \qquad
 \underbrace{\begin{tikzpicture}[x=2.7mm,y=2.7mm,baseline=0pt,line width=.35pt]\draw (0,0)--(0,.80)--(4,.80)--(4,0);\draw (1,0)--(1,.80);\draw (2,0)--(2,.40)--(3,.40)--(3,0);\draw (5,0)--(5,.30);\end{tikzpicture}}_{\word{001102}}.
\]

\begin{example}
The singleton and the three-point block give
\[
 \eta:\cc\to H,\quad \eta(1)=\sum_a e_a,\qquad
 \mathsf Y:H\otimes H\to H,\quad \mathsf Y(e_a\otimes e_b)=\delta_{ab}e_a.
\]
Thus $\eta^*$ caps a singleton by summing its index, while $\mathsf Y$ merges neighbouring positions and $\mathsf Y^*(e_a)=e_a\otimes e_a$ duplicates one index. The four-point crossing gives
\[
 \xi_{\word{0101}}=\sum_{a,b}e_a\otimes e_b\otimes e_a\otimes e_b.
\]
Adjoining an individual crossing partition to the non-crossing maps generates the classical dual \cite[Lemmas 6.3--6.4 and Theorem 6.5]{BCS}; see also \cite[Section 5]{McC}.
\end{example}

\subsection{Dependence on the parameter}
For fixed $k$, all $|P(k)|$ partition vectors are independent if $N\geq k$. When $N<k$ they are dependent, and the vectors indexed by partitions with at most $N$ blocks form a basis of $\homc{\PP}{0}{k}$ \cite[Proposition 3.3]{GW}. Section~\ref{sec:coords} gives the corresponding equality-pattern basis and the triangular change of coordinates.

For every $N\geq4$ and every $k$, the non-crossing vectors are independent \cite[Theorem 9.9]{BanicaBook}. Therefore
\[
                   \dim\homc{\NC}{0}{k}=C_k\qquad(N\geq4).
\]
The orthogonal difference
\[
 X_k=\homc{\CC}{0}{k}\ominus\homc{\NC}{0}{k}
    =\homc{\CC}{0}{k}\cap\homc{\NC}{0}{k}^{\perp}
\]
is defined at every parameter, using the standard inner product on $H^{\otimes k}$. If $w$ belongs to the larger Hom space but not the non-crossing space, subtracting its orthogonal projection onto $\homc{\NC}{0}{k}$ produces a nonzero vector in $X_k$. This projection differs from a choice of formal crossing part when partition vectors are dependent; compare \cite[Section 4.3]{McC}.

\subsection{Tannaka--Krein operations}
The notation $\operatorname{Op}_{\CC}(k,l)$ denotes Tannaka--Krein operations from $\homc{\CC}{0}{k}$ to $\homc{\CC}{0}{l}$, as in \cite[Section 4.3]{McC}. These include constructions using tensor products, composition and adjoints, as well as multiplication by a fixed intertwiner.

The rotation $T_r$ moves the last leg to the first. Its inverse satisfies
\[
 T_{r^{-1}}(e_{i_1}\otimes\cdots\otimes e_{i_k})
      =e_{i_2}\otimes\cdots\otimes e_{i_k}\otimes e_{i_1}.
\]
Bending a leg using the cup and cap implements these rotations on fixed vectors. Taking the adjoint and bending back implements the conjugate-linear reflection
\[
       (\overline{T_s}(v))_{i_1\ldots i_k}
                            =\overline{v_{i_k\ldots i_1}}.
\]
The rotations $T_{r^n}$ and $\overline{T_s}$ belong to $\operatorname{Op}_{\CC}(k,k)$ \cite[Proposition 4.9]{McC}. They preserve both Hom spaces defining $X_k$, and are unitary and antiunitary, respectively; hence they preserve $X_k$.

\subsection{Haar averaging}\label{sec:haar}
For the Haar state $h$ of $\GG$, the operator
\[
                          (\id\otimes h)(u^{\otimes k})
\]
is the orthogonal projection onto $\homc{\CC_{\GG}}{0}{k}$ \cite[Section 2]{BC}; see also \cite[Theorems 3.18 and 3.20]{BanicaBook}. Its trace is $h(\chi^k)$, where $\chi=\sum_i u_{ii}$, and its $(\mathbf i,\mathbf j)$ entry is
$h(u_{i_1j_1}\cdots u_{i_kj_k})$. Equality of the Hom spaces therefore gives equality of the character and individual monomial moments. The corresponding consequence for intermediate quantum permutation groups is \cite[Appendix A, Theorem A.1]{McC}.

\section{The first difference and its coordinates}\label{sec:coords}

For the repeated tensor calculations, abbreviate
\[
       F_k=\homc{\CC}{0}{k},\qquad U_k=\homc{\NC}{0}{k}.
\]
Then the orthogonal difference defined in Section~\ref{sec:concrete} is $X_k=F_k\ominus U_k$.

\subsection{Annihilation by lower intertwiners}
For $D\in\homc{\NC}{k}{l}$, closure under composition gives $D(F_k)\subseteq F_l$. If $v\in X_k$ and $w\in U_l$, then
\[
                     \langle w,Dv\rangle=\langle D^*w,v\rangle=0,
\]
since $D^*w\in U_k$. Thus $D(X_k)\subseteq X_l$ at every pair of degrees.

\begin{lemma}\label{lem:lower}
Suppose $F_l=U_l$ for $l<k$. For every $v\in X_k$ and every $D\in\homc{\NC}{k}{l}$ with $l<k$, one has $Dv=0$.
\end{lemma}
\begin{proof}
The preceding inclusion gives $Dv\in X_l=\{0\}$.
\end{proof}

In the notation of \cite[Section 7.1]{McC}, the singleton capping $S_x=R_{[k]\setminus\{x\}}$ sums the index at position $x$ and retains the other positions in order. The map $M_{x,x+1}$ merges its two indicated neighbours, using $\mathsf Y$ at those positions. These maps belong to $\homc{\NC}{k}{k-1}$. The cyclic merge is the Tannaka--Krein operation
\[
                         M_{k,1}=M_{1,2}\circ T_r.
\]
Its first output is the common value of the last and first input positions, followed by positions $2,\ldots,k-1$. Since $T_r(X_k)=X_k$, Lemma~\ref{lem:lower} also gives $M_{k,1}v=0$.

For $k\geq2$, let $E_k$ be the subspace of $\homc{\PP}{0}{k}$ defined by
\[
 E_k=\bigcap_{x=1}^k\ker S_x\ \cap\
     \bigcap_{x=1}^{k-1}\ker M_{x,x+1}\ \cap\ \ker M_{k,1}.
\]
At a first new degree, $X_k\subseteq E_k$.

\subsection{Equality patterns, dual coordinates and partition coefficients}
For a multi-index $\mathbf i=(i_1,\ldots,i_k)$, its kernel $\ker\mathbf i$ is the partition of $[k]$ into the level sets of the map $a\mapsto i_a$. Write $\PP_N(k)$ for the partitions with at most $N$ blocks, as in \cite[Appendix A]{McC}. Here $|p|$ is the number of blocks of $p$. Set $p\preceq q$ when $p$ refines $q$, so the discrete partition is the least element. The one-row partition map has entries
\[
 (\xi_p)_{\mathbf i}=\delta_p(\mathbf i)
      =\mathbf1_{\{p\preceq\ker\mathbf i\}}.
\]
Define the \emph{exact equality-pattern vector} by
\[
                  (\epsilon_p)_{\mathbf i}=\mathbf1_{\{\ker\mathbf i=p\}}.
\]
Thus $\xi_p$ requires equality within each block of $p$, whereas $\epsilon_p$ also requires different blocks to have different labels. Both are column vectors in $H^{\otimes k}$.

For the four-point crossing,
\begin{align*}
 \xi_{\word{0101}}&=\sum_{a,b=1}^N e_a\otimes e_b\otimes e_a\otimes e_b,\\
 \epsilon_{\word{0101}}&=\sum_{a\ne b}e_a\otimes e_b\otimes e_a\otimes e_b,\\
 \xi_{\word{0101}}&=\epsilon_{\word{0101}}+\epsilon_{\word{0000}}.
\end{align*}
At $N=3$, the first sum has nine words and the second has six. At $N=2$, the three-block pattern $\word{012}$ has no realisation: $\epsilon_{\word{012}}=0$, while $\xi_{\word{012}}$ is the sum of all $2^3$ elementary basis words.

The falling factorial is
\[
        \fall Nr=N(N-1)\cdots(N-r+1),\qquad \fall N0=1.
\]
Assigning distinct labels successively to the $|p|$ blocks gives exactly $\fall N{|p|}$ realisations. There are none if $|p|>N$. For example, at $N=6$ the counts for $1,2,3,6$ blocks are $6,30,120,720$, while a seven-block pattern has count zero. Since each nonzero entry of $\epsilon_p$ is one,
\[
                       \|\epsilon_p\|^2=\fall N{|p|}.
\]
The supports of distinct $\epsilon_p$ are disjoint. Permutations of the $N$ labels act transitively on the words with a given equality pattern, so their invariant vectors have constant entries on each pattern. Therefore the nonzero $\epsilon_p$, indexed by $\PP_N(k)$, form an orthogonal basis of $\homc{\PP}{0}{k}$. This agrees with the finite-parameter partition-map basis in \cite[Proposition 3.3]{GW}.

For $v\in\homc{\PP}{0}{k}$, denote its entry on a realisable pattern $p$ by $v[p]$ and put
\[
 b_p=\fall N{|p|}v[p]\quad(p\in \PP_N(k)),\qquad
 b_p=0\quad(p\notin \PP_N(k)).
\]
Such entries will also be called \emph{physical entries}: the term means only that the pattern can be realised with the $N$ labels. The relation between the two vector families is
\[
                         \xi_p=\sum_{q\succeq p}\epsilon_q.
\]
It gives the dual coordinates and their inverse transform:
\begin{equation}\label{eq:moments}
 y_p=\langle\xi_p,v\rangle=\sum_{q\succeq p}b_q,
 \qquad b_p=\sum_{q\succeq p}\mu(p,q)y_q.
\end{equation}
These scalar products, also called moment coordinates below, are neither partition coefficients nor individual Haar moments. For fixed $p$, both sums range over coarsenings of $p$.

For a partition expansion $v=\sum_q\alpha_q\xi_q$, the entry at a realisable pattern $p$ is instead a sum over refinements. In the stable range, or after specifying values on every missing pattern, the second inversion is
\begin{equation}\label{eq:coefficients}
                v[p]=\sum_{q\preceq p}\alpha_q,
       \qquad \alpha_q=\sum_{p\preceq q}\mu(p,q)v[p].
\end{equation}
The direction differs because $y_p$ pairs $v$ with $\xi_p$, while $v[p]$ evaluates the vectors in its partition expansion. For $N<k$, a completed value on a missing pattern is a choice rather than an entry of $v$; individual $\alpha_q$ may depend on that choice.

The M\"obius function of the ordinary partition lattice is
\begin{equation}\label{eq:mu}
 \mu(p,q)=
 \begin{cases}
 \displaystyle\prod_{B\in q}(-1)^{h_B-1}(h_B-1)!,&p\preceq q,\\
 0,&\text{otherwise},
 \end{cases}
 \qquad h_B=\#\{A\in p:A\subseteq B\}.
\end{equation}
This formula and the product decomposition of intervals are given in \cite[Lecture 10, Exercises 10.31--10.33]{NS}. For example, joining two blocks gives $\mu=-1$, and joining three singleton blocks gives $\mu=2$. In general, $[p,q]$ is the product of ordinary partition lattices on the $h_B$ blocks. On a partition lattice of $m$ elements, assign each block of size $a$ the weight $(-1)^{a-1}(a-1)!$. Summing products of block weights counts permutations by their cycle decomposition with their signs. It is one for $m=1$ and zero for $m>1$, the latter by pairing permutations using a fixed transposition. This is the defining M\"obius recurrence and proves \eqref{eq:mu}.

\begin{example}[Both inversions on four points]\label{ex:inversions}
Take $N\geq4$ and $v=\xi_{\word{0101}}$. Its entries are one on $\word{0101}$ and $\word{0000}$, and zero on every other exact pattern. For any $q$,
\[
 y_q=\fall N2\,\mathbf1_{\{q\preceq\word{0101}\}}+N.
\]
In particular $y_{\word{0101}}=N^2$, $y_{\word{0000}}=N$ and the discrete coordinate is also $N^2$. The first inversion gives
\[
                    b_{\word{0101}}=N^2-N=\fall N2.
\]
The second gives the unique partition expansion, whose only nonzero coefficient is $\alpha_{\word{0101}}=1$. At the one-block partition,
\[
 \alpha_{\word{0000}}
 =v[\word{0000}]+\mu(\word{0101},\word{0000})v[\word{0101}]
 =1-1=0.
\]
Thus the first inversion converts scalar products to weighted entries, and the second converts entries to partition coefficients.
\end{example}

\subsection{The complete coordinate model}
Let $\HH_k$ be the partitions of $k$ cyclic positions with no singleton block and no neighbouring positions in the same block. For any $p\in P(k)$ write
\[
                          m_p=(\mu(p,q))_{q\in\HH_k}.
\]
\begin{prop}\label{prop:coordinates}
The map $v\mapsto(y_q)_{q\in\HH_k}$ identifies $E_k$ with
\begin{equation}\label{eq:physical}
 \mathcal E_{k,N}
     =\{y\in\cc^{\HH_k}:m_py=0\ \hbox{whenever }|p|>N\}.
\end{equation}
Its inverse is
\begin{equation}\label{eq:physicalinverse}
              v[p]=\frac{m_py}{\fall N{|p|}}\qquad(|p|\leq N).
\end{equation}
In particular the coordinates are free when $N\geq k$.
\end{prop}
\begin{proof}
A deletion at a position vanishes if and only if its scalar products with all $(k-1)$-point partition vectors vanish. Taking its adjoint inserts a singleton at that position, so this is precisely $y_q=0$ for those $q$ having that singleton. Spanning of the target classical space suffices; independence is unnecessary.

A merge at neighbouring positions vanishes if and only if $v[p]=0$ for all realisable patterns identifying those positions. For missing patterns $b_p=0$ already. The set of patterns identifying the neighbours is closed upwards under coarsening. Equation~\eqref{eq:moments} therefore makes this condition equivalent to $y_q=0$ on that same set.

The remaining $y$ coordinates are exactly those indexed by $\HH_k$. Necessarily their inverse transform vanishes on missing patterns, giving \eqref{eq:physical}. Conversely take a vector satisfying those relations, set all other $y$ coordinates to zero and invert on the full lattice. The missing entries of $b$ are zero, so \eqref{eq:physicalinverse} constructs a unique tensor in $H^{\otimes k}$. The two preceding equivalences show that every deletion and cyclic merge vanishes. Finally its moments are the prescribed ones by inversion.
\end{proof}
Every non-crossing partition has an interval block. Such a block is either a singleton or contains neighbouring positions. Hence $E_k\perp U_k$.

Enumeration by the partition words of Section~\ref{sec:concrete} gives the following counts. For example, $\word{0101202}=\{\{1,3,6\},\{2,4\},\{5,7\}\}$ belongs to $\HH_7$.
\begin{center}\small
\begin{tabular}{@{}crrrrrl@{}}\toprule
$k$&2 blocks&3 blocks&4 blocks&5 blocks&$|\HH_k|$&Rotation orbit lengths\\\midrule
7&0&14&0&0&14&$7^{\times2}$\\
8&1&34&31&0&66&$1^{\times2},2^{\times2},4^{\times5},8^{\times5}$\\
9&0&76&231&0&307&$1,3^{\times3},9^{\times33}$\\
\bottomrule\end{tabular}
\end{center}
These counts are checked by generating all restricted-growth words and testing the two defining conditions. They concern the ambient coordinates; at small $N$ the relations in \eqref{eq:physical} still have to be imposed.

\subsection{Rotation characters and real forms}
On moment columns the induced actions are
\[
 (T_ry)_q=y_{r^{-1}q},\qquad
 (\overline{T_s}(y))_q=\overline{y_{sq}}.
\]
The same operation symbols denote these coordinate actions. Let $\zeta_k=\exp(2\pi\ii/k)$. Label character $j$ by
\begin{equation}\label{eq:character}
                       y_{r^{-1}q}=\zeta_k^j y_q.
\end{equation}
Since $\xi_{r^{-1}q}=T_{r^{-1}}\xi_q$ and the inner product is linear in its second variable, this is equivalent to
\[
                  T_rv=\zeta_k^jv,
                  \qquad T_{r^{-1}}v=\zeta_k^{-j}v.
\]
These are the left-shift labels used by the supplementary programs.

On an orbit of length $l$, \eqref{eq:character} allows one free coordinate if $k\mid lj$ and none otherwise. Assigning $1,\zeta_k^j,\ldots,\zeta_k^{(l-1)j}$ to the successive partitions $q,r^{-1}q,\ldots,r^{-(l-1)}q$ of an allowed orbit gives a basis. Disjoint supports prove independence, and the recurrence proves completeness.

The conjugate-linear involution obeys
\[
           \overline{T_s}\,T_{r^{-1}}\,\overline{T_s}=T_r.
\]
If $T_{r^{-1}}v=\lambda v$, then
\[
 T_{r^{-1}}\overline{T_s}(v)
   =\overline{T_s}(T_rv)
   =\overline{\lambda^{-1}}\,\overline{T_s}(v)
   =\lambda\overline{T_s}(v).
\]
Each rotation eigenspace is therefore preserved by the conjugate-linear reflection. A Fourier projection of a nonzero $X_k$ supplies a nonzero eigenvector. At least one of
\[
            \frac{v+\overline{T_s}(v)}2,
            \qquad\frac{v-\overline{T_s}(v)}{2\ii}
\]
is nonzero and fixed by $\overline{T_s}$. Positivity calculations can consequently be made on the real form
$\{v:T_rv=\zeta_k^jv,\ \overline{T_s}(v)=v\}$.

If reflection pairs two distinct rotation orbits, the corresponding real form has two basis vectors; a self-reflected orbit contributes one. Section~\ref{sec:characters} gives the explicit construction at nine. At seven and eight, the sparse bases in the supplementary data satisfy the rotation and conjugate-linear-reflection equations. Their dimensions follow from the orbit rule, and a nonzero minor over a finite field proves independence.

A nonzero algebraic minor remains nonzero under every field embedding. Positivity is established at the specified complex embedding on the real form fixed by $\overline{T_s}$. Partner characters follow by conjugating the necessary equations, whose tensor coefficients are real.

\section{Planar contractions and their quadratic equations}\label{sec:contractions}

The two-copy method of \cite[Sections 7.3--7.4 and 9]{CT} turns a new fixed vector into a lower-degree fixed vector. Its crossing coefficients must then vanish. To use this method, the order in which the uncontracted legs remain on the boundary has to be fixed before any coefficient is computed.

\subsection{Bending and composition}
For $v,w\in F_k$ and $0\leq h\leq k$, put
\begin{equation}\label{eq:P}
             P_h(v,w)_{ab}=\sum_{I\in\{1,\ldots,N\}^h}
                                  v_{aI}w_{I^{\rm rev}b},
                 \qquad |a|=|b|=k-h .
\end{equation}
This is a bilinear operation $F_k\times F_k\to F_{2k-2h}$. To see its type, bend $h$ legs of the first vector and $k-h$ of the second, giving maps $h\to k-h$ and $k-h\to h$, compose, and bend the remaining upper row back. Equivalently, contract the middle $2h$ legs of $v\otimes w$ with the nested cap
\[
 R_h^*(e_I\otimes e_J)=\mathbf1_{\{J=I^{\rm rev}\}}.
\]
The reversal is forced by the planar cap; replacing it by equality in the same order inserts crossings.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=.7cm,thick]
\draw[rounded corners] (0,0) rectangle (2.5,1.4);
\draw[rounded corners] (5,0) rectangle (7.5,1.4);
\node at (1.25,.7){$v$};\node at (6.25,.7){$w$};
\draw (0,.7)--(-.6,.7); \node[left] at (-.6,.7){$a$};
\draw (7.5,.7)--(8.1,.7); \node[right] at (8.1,.7){$b$};
\foreach \y/\l/\r in {1.15/i_1/i_1,.7/\cdots/\cdots,.25/i_h/i_h}{
\draw (2.5,\y)--(5,\y);
\node[above,inner sep=1pt,font=\small] at (3,\y){$\l$};
\node[above,inner sep=1pt,font=\small] at (4.5,\y){$\r$};}
\node at (3.75,-.6){output boundary: $a\,b$};
\end{tikzpicture}
\caption{The shared strings of $P_h$. Their order on the two disc boundaries is opposite. All components of $I$ are summed. For $L$, take $a=abc$, $b=def$, $I=ijkl$; for $S$, take $a=abcd$, $b=efgh$, $I=ijkl$.}\label{fig:P}
\end{figure}

For $w\in F_n$, the cyclic merge $M_{n,1}=M_{1,2}T_r$ retains the common endpoint label first. Rotating its output gives
\begin{equation}\label{eq:D}
 T_{r^{-1}}M_{n,1}w=(\id^{\otimes(n-2)}\otimes\mathsf Y)T_{r^{-1}}w,
 \qquad (T_{r^{-1}}M_{n,1}w)_{xt}=w_{txt},\quad |x|=n-2.
\end{equation}
Here the leftmost rotation acts on $n-1$ output legs, whereas the rotation on the right acts on $n$ input legs. This is the cyclic merge convention of \cite[Section 7.1]{McC}, with its retained label moved from the first output position to the last.

The four operations used at degrees seven and eight are:
\begin{align}
 L(v)&=P_4(v,v) &&(F_7\to F_6),\label{eq:L}\\
 G(v)&=T_{r^{-1}}M_{8,1}P_4(T_rv,T_{r^{-1}}v)&&(F_8\to F_7),\label{eq:G}\\
 S(v)&=P_4(v,v)&&(F_8\to F_8),\label{eq:S}\\
 B(v)&=T_{r^{-1}}M_{9,1}M_{5,6}
                              P_3(T_rv,T_{r^{-1}}v)&&(F_8\to F_8).
                                                        \label{eq:B}
\end{align}
The intermediate type in \eqref{eq:B} is $F_{10}\to F_9\to F_8$. Each step is a Tannaka--Krein operation, so the construction is valid before agreement in those degrees is known.

Here are their full index formulas, including the output boundary:
\begin{align*}
 L(v)_{abcdef}&=\sum_{i,j,k,l}v_{abcijkl}v_{lkjidef},\\
 G(v)_{abcdeft}&=\sum_{i,j,k,l}v_{abcijklt}v_{tlkjidef},\\
 S(v)_{abcdefgh}&=\sum_{i,j,k,l}v_{abcdijkl}v_{lkjiefgh},\\
 B(v)_{abcsdeft}&=\sum_{i,j,k}v_{abcsijkt}v_{tkjisdef}.
\end{align*}
When $v$ is a rotation eigenvector, the scalar factors arising from $T_rv$ and $T_{r^{-1}}v$ cancel.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=.53cm,thick]
\foreach \s/\ttl in {0/G,6.4/B}{
 \begin{scope}[xshift=\s cm]
 \node at (2.4,5.7) {$\ttl$};
 \draw[fill=black!3,rounded corners=2pt] (.5,.35) rectangle (1.37,4.8);
 \draw[fill=black!3,rounded corners=2pt] (3.43,.35) rectangle (4.3,4.8);
 \node at (.94,2.6) {$v$}; \node at (3.86,2.6) {$v$};
 \foreach \y/\l/\r in {4/c/d,2.6/b/e,1.2/a/f}
 {\draw (.04,\y)--(.5,\y) (4.3,\y)--(4.76,\y);
  \node[left] at (.04,\y) {$\l$};\node[right] at (4.76,\y) {$\r$};}
 \foreach \y in {.8,1.65,2.5,3.35,4.2} {\draw (1.37,\y)--(3.43,\y);}
 \draw (2.4,.8)--(2.4,-.15);\fill (2.4,.8) circle (1.35pt);
 \node[below] at (2.4,-.15){$t$};
 \end{scope}}
\foreach \y/\a in {4.2/i,3.35/j,2.5/k,1.65/l}
{\node[above,font=\scriptsize,inner sep=1pt] at (1.72,\y){$\a$};}
\foreach \y/\a in {3.35/i,2.5/j,1.65/k}
{\node[above,font=\scriptsize,inner sep=1pt] at (8.12,\y){$\a$};}
\draw (8.8,4.2)--(8.8,4.95);\fill (8.8,4.2) circle (1.35pt);
\node[right] at (8.8,4.8){$s$};
\end{tikzpicture}
\caption{Read the outer boundary from $a$ through $b,c$ and clockwise. An undotted internal string is summed. A dot retains its label as an output. Thus $G$ has boundary $abcdeft$ and $B$ has boundary $abcsdeft$.}\label{fig:GB}
\end{figure}

The boundary order $abcdeft$ is essential. For example, on both inputs take the non-crossing partition with blocks
\[
                \{1,8\},\quad\{3,4\},\quad\{5,6\},\quad\{2\},\quad\{7\}.
\]
The formula for $G$ gives $N^2\mathbf1_{\{a=t=f\}}\mathbf1_{\{c=d\}}$. This is a non-crossing output in the displayed order. If the same entries were assigned boundary $abctdef$, its blocks would cross. In the stable seven-point range this contradicts preservation of the non-crossing space.

\subsection{Extracting a quadratic equation}
For an $m$-point output in the stable range, define
\[
                  \alpha_q(w)=\sum_{p\preceq q}\mu(p,q)w[p].
\]
If $w\in U_m$, every $\alpha_q(w)$ with crossing $q$ is zero. At a first difference of degree seven, $L(v)\in F_6=U_6$; at degree eight, $G(v)\in F_7=U_7$. These give necessary quadratic equations.

For a polynomial description put $x=N-k$ and $u=\fall Nk v$. Equation~\eqref{eq:physicalinverse} becomes
\begin{equation}\label{eq:scaled}
                   u[p]=a_{k,r}(x)m_py,\qquad
                   a_{k,r}(x)=\prod_{a=1}^{k-r}(x+a),\quad r=|p|.
\end{equation}
To evaluate an output pattern $p_0$ with $b$ colours, extend its canonical word by the internal labels. Each internal label is either an old colour or the next unused colour. If exactly $s$ new colours occur, the multiplicity is
\[
                               \fall{N-b}s.
\]
Read the two input patterns $p_L,p_R$ from the displayed formulas. The contribution is
\begin{equation}\label{eq:rowconstruction}
       \fall{N-b}s\,
       a_{k,|p_L|}(x)a_{k,|p_R|}(x)
                   (m_{p_L}y)(m_{p_R}y).
\end{equation}
Sum over the extensions and then apply the output M\"obius inversion. The result is a polynomial quadratic form. Identifications of cyclic neighbours give zero input entries by Proposition~\ref{prop:coordinates}, so these terms may be omitted. 

For $y=Qz$ in a chosen character basis, denote by $\mathsf D_q(x)$ twice the symmetric matrix of the resulting quadratic form:
\[
                       \alpha_q(L(u))=\tfrac12 z^{\mathsf T}\mathsf D_q(x)z
\]
and similarly for the other operations. The supplement stores its upper triangle. Thus an off-diagonal stored entry is used twice when evaluating the quadratic form. This convention avoids halves and accounts for the factor four in the worked identity below.

\begin{example}[One contribution to an entry]\label{ex:contractionentry}
At seven take the fixed-character coordinates $s,t$ on the two orbits represented by $\word{0101202}$ and $\word{0102012}$. Choose output word $010101$ in $L$, and let the four internal labels be distinct new colours, represented by $2345$. The two input words reduce to
\[
                              0102345,\qquad0123454.
\]
For each, $m_py=-6s-2t$. Each has six blocks, so its value in $u$ is $(N-6)(-6s-2t)$. There are $\fall{N-2}4$ realisations of the internal colours. This group contributes
\[
                     \fall{N-2}4(N-6)^2(-6s-2t)^2
\]
to the \emph{output value} $L(u)[010101]$. For $N=7$ its multiplicity is $120$. To obtain $\alpha_{010101}$ one must still add the other internal equality patterns and apply the output inversion. The full necessary coefficient is obtained only after that summation and inversion.
\end{example}

On a complex $d$-dimensional character space, full rank of the rows as linear forms on $\Sym^2\cc^d$ forces every $z_i^2$ to vanish. On a reflection-fixed basis, $z\in\rr^d$, and a positive-definite real combination of the real and imaginary parts of the rows suffices instead. The following sections use these rank and positivity criteria.

\section{Input relations and intrinsic output at small parameters}\label{sec:quotients}

There are two different quotient questions when the number of colours is smaller than the tensor degree. The input moment vector has to represent an actual tensor. The formal coefficients of an output have to be interpreted independently of the values assigned to missing equality patterns.

\subsection{A linear-algebra lemma}
Let $\mathcal A_m=\cc^{P(m)}$ be the space of completed pattern-value lists. Restriction to patterns with at most $N$ blocks gives the tensor in $\homc{\PP}{0}{m}$. Its kernel is spanned by the coordinate vectors $\delta_p$ for $|p|>N$. Apply the coefficient inversion
\[
                   (\mathcal I f)_q=\sum_{p\preceq q}\mu(p,q)f_p.
\]
Let $Q$ be a list of crossing partitions used as output tests. The matrix of missing-value ambiguities on these rows is
\begin{equation}\label{eq:ambiguity}
                        A_{q,p}=\mu(p,q),\qquad q\in Q,\ |p|>N .
\end{equation}

\begin{lemma}[The two quotient constructions]\label{lem:quotient}
On the input side, realisable dual-coordinate vectors are exactly the kernel \eqref{eq:physical}. On the output side, a linear combination $\sum_{q\in Q}\lambda_q \alpha_q$ is independent of completion if and only if $\lambda^{\mathsf T}A=0$. Such a combination vanishes on every tensor in $U_m$.

For rotation-difference rows $\alpha_q-\alpha_{r^{-1}q}$, replace $A_{q,p}$ by
\[
                             \mu(p,q)-\mu(p,r^{-1}q).
\]
If $w-T_{r^{-1}}w\in U_m$, every completion-independent combination of these rows vanishes on $w$.
\end{lemma}
\begin{proof}
The input assertion is Proposition~\ref{prop:coordinates}. Two output completions differ by $\sum_{|p|>N}t_p\delta_p$, whose coefficient difference on $Q$ is $At$. A row functional descends to the quotient precisely when it kills all these differences.

If the physical output belongs to $U_m$, choose a completion obtained from an actual non-crossing partition expansion. Its crossing coefficients are zero, proving the assertion for every intrinsic combination.

For the last assertion, set $\bar w=m^{-1}\sum_{a=0}^{m-1}T_{r^{-a}}w$. Then $w-\bar w\in U_m$. Complete $\bar w$ equivariantly by averaging any completion, and complete $w-\bar w$ through a non-crossing expansion. The first completion has all coefficient rotation differences zero; the second has crossing coefficients zero. Their sum proves the assertion. Thus the resulting functional is independent of the chosen completion.
\end{proof}

The lemma concerns arbitrary linear combinations of coefficient tests. It does not assert that every individual crossing coefficient is physical at small $N$. In computations, annihilation of the ambiguity columns is checked separately for each contraction family. That prevents cancellation between unrelated completions.

\subsection{Specialisation of the polynomial construction}
For an exceptional integer $n<k$, take $y\in\mathcal E_{k,n}$. In the formal parameter $X$, define
\[
               u_X[p]=\prod_{a=|p|}^{k-1}(X-a)\,m_py .
\]
This is the polynomial in \eqref{eq:scaled} with $x=X-k$. A missing input pattern has $m_py=0$, so its polynomial is identically zero. If $|p|\leq n$, there is exactly one factor $X-n$, and
\begin{equation}\label{eq:taylor}
        [\,u_X[p]/(X-n)\,]_{X=n}
          =c_{k,n}v[p],\qquad
        c_{k,n}=\prod_{\substack{0\leq a<k\\a\ne n}}(n-a)\ne0.
\end{equation}

\begin{prop}[Exceptional quadratic equations]\label{prop:taylor}
For any of $L,G,S,B$, the coefficient of $(X-n)^2$ in its polynomial output, restricted to physical output patterns, is $c_{k,n}^2$ times the actual contraction of $v$. Thus, after annihilating the missing-output ambiguity as in Lemma~\ref{lem:quotient}, the coefficient of order two gives a necessary physical equation. Its common scale $c_{k,n}^2$ is positive.
\end{prop}
\begin{proof}
Each nonzero input term has a first-order zero at $X=n$, so the order-two coefficient of a product is the product of the first derivatives in \eqref{eq:taylor}. For a physical output with $b$ colours, an extension with $s$ new colours is weighted by $\fall{X-b}s$. At $X=n$ this is its actual number of realisations; it is zero if more than $n$ total colours are needed. Terms with missing input patterns were already identically zero. Summing proves the claim on physical output patterns.

Values of the Taylor coefficient on nonexistent output patterns merely define one completion. Lemma~\ref{lem:quotient} removes its ambiguity before it is used. The same argument applies to rotation differences, since taking coefficients and rotation commute.
\end{proof}

For the cases below,
\[
                 c_{7,6}=720,\qquad c_{8,7}=5040,\qquad c_{8,6}=-720 .
\]
The last negative sign causes no reversal of a positivity inequality: the contractions are quadratic and the scale is its square.

\subsection{A complete exceptional example at \texorpdfstring{$N=7$}{N=7}}\label{sec:example7}
At eight points there is just one missing equality pattern when $N=7$, namely $d=\word{01234567}$. Its vanishing indicator gives the relation
\begin{equation}\label{eq:one_relation}
                       \sum_{q\in P(8)}\mu(d,q)\xi_q=0.
\end{equation}
Indeed this sum is the equality-pattern indicator $\epsilon_d$ by coefficient inversion. Taking its scalar product with $v\in E_8$, only $q\in\HH_8$ remain.

Their block-size types, counts and coefficients in this relation are:
\begin{center}
\begin{tabular}{@{}crr@{}}\toprule
Block sizes&Number&$\mu(d,q)$\\\midrule
$4,4$&1&36\\
$4,2,2$&6&$-6$\\
$3,3,2$&28&$-4$\\
$2,2,2,2$&31&1\\\bottomrule
\end{tabular}
\end{center}
Thus the input relation is explicitly
\begin{equation}\label{eq:input7}
 36y_{\word{01010101}}
 -6\sum_{\operatorname{type}(q)=(4,2,2)}y_q
 -4\sum_{\operatorname{type}(q)=(3,3,2)}y_q
 +\sum_{\operatorname{type}(q)=(2,2,2,2)}y_q=0 .
\end{equation}
It is invariant under rotation and removes one dimension from the fixed character block. The physical space has dimension $65$ rather than $66$.

For an actual output test, take
\[
 q_1=\word{01012345},\qquad q_2=\word{01202345}.
\]
Both have two crossing pairs and four singletons, and
$\mu(d,q_1)=\mu(d,q_2)=1$. Consequently $\alpha_{q_1}-\alpha_{q_2}$ is intrinsic. For each $q_i$, its coefficient is
\[
           w[q_i]-w[q_i\text{ with first pair split}]
                  -w[q_i\text{ with second pair split}]+w[d].
\]
Subtract the two expressions. The nonexistent value $w[d]$ cancels and all six remaining terms have six or seven blocks. This is a nonzero functional on actual tensors: on the equality indicator of $q_1$ its value is one. If $w\in U_8$, it vanishes. Both the input restriction and the output equation use only equality patterns realisable with seven labels.

At $N=6$ there are $29$ missing patterns in the full eight-point space, but their restrictions to $\HH_8$ have rank nine. The dimensions after the missing-pattern relations of the reflection-fixed character blocks used later are
\begin{center}
\begin{tabular}{@{}crrr@{}}\toprule
$N$&$j=0$&$j=2$&$j=4$\\\midrule
7&13&10&12\\
6&11&8&10\\\bottomrule
\end{tabular}
\end{center}
The primitive odd blocks have dimension five at both parameters. The dimensions follow by exact row reduction of \eqref{eq:physical}, after the independently checked character basis is inserted. The relation, the six-term test and these dimensions have separate exact checks in the supplement; see Appendix~\ref{sec:arithmetic}.

\subsection{Comparison with Palcoux at seven points}\label{sec:palcouxcomparison}
Palcoux works with a complex fusion category and a fibre-compatible tensor functor to $\operatorname{Rep}(S_n)$, carrying the generating permutation algebra to the usual one and not an equivalence \cite[Section 11]{Palcoux}. The compact quantum-group application concerns finite intermediates.

His proof of Proposition 11.7 normalises crossing representatives using a rotation-invariant functional $\ell$ with $\ell(r)=8$ on the unique relation. The half-turn theorem of Claude and Teo then leaves $45$ coordinates, reduced by quadratic and cubic equations through $45\to25\to13$. A quartic Macaulay matrix has full rank $1820$ modulo $1048433$. This proves emptiness of a geometric projective special fibre. Properness over $\mathbb Z_{(1048433)}$ gives a closed image in the local base. A nonempty generic fibre would put the generic point in that image, and its closure would contain the closed point, contradicting the empty geometric special fibre. Thus the generic fibre is empty. This argument concerns the whole projective solution space, rather than a lift of individual modular ideal memberships.

The relation is the same one as \eqref{eq:one_relation}. In the present coordinates, retain the dual coordinates subject to \eqref{eq:input7}, and descend output functionals through Lemma~\ref{lem:quotient}. This presents the quotient intrinsically and also accommodates the larger relation spaces at six points. The resulting calculations use nonzero minors or positivity, with the precise lifting and embedding requirements of Appendix~\ref{sec:arithmetic}. The common mathematical content is the use of permitted contractions on candidate tensors and the removal of the spurious direction created by a partition relation.

\section{The seventh moment}\label{sec:seven}

The uniform seventh-moment theorem is due to Claude and Teo Banica \cite[Theorem 9.5]{CT}. The proof below develops its rank and positive-form calculations in the present coordinates, including the scales needed subsequently at eight.

Assume $F_l=U_l$ for $l\leq6$. If $X_7\ne0$, its Fourier decomposition has a nonzero character component in $E_7$. Every character has dimension two, since $\HH_7$ has two orbits of length seven.

\subsection{The fixed character: an explicit positive identity}
Let $s,t$ be the moment values on the orbits of $\word{0101202}$ and $\word{0102012}$. These orbits are each preserved by reflection. On the reflection-fixed fixed space, $s,t$ are real. Put $x=N-7$ and $u=\fall N7v$.
\begin{prop}[The seven-point identity]\label{prop:sevenidentity}
For $N\geq7$,
\begin{equation}\label{eq:sevenidentity}
 \frac{\alpha_{\word{010101}}(L(u))-\alpha_{\word{000101}}(L(u))}
                          {2(x+1)^2}
               =a(x)s^2+b(x)(s-t)^2+c(x)t^2,
\end{equation}
where the coefficients in ascending powers of $x$ are
\begin{center}\small
\begin{tabular}{@{}c rrrrrrrr@{}}\toprule
&$1$&$x$&$x^2$&$x^3$&$x^4$&$x^5$&$x^6$&$x^7$\\\midrule
$a$&19188&45232&37576&15595&3622&480&34&1\\
$b$&3672&2743&733&81&3&0&0&0\\
$c$&620&12924&16100&8483&2370&368&30&1\\\bottomrule
\end{tabular}
\end{center}
Consequently the fixed character of $X_7$ is zero for every $N\geq7$.
\end{prop}
\begin{proof}
Construct the two rows by \eqref{eq:rowconstruction}, on the two orbit-indicator basis vectors. Subtract and divide the doubled symmetric matrices by $4(x+1)^2$. The upper triangle is
\[
                               (a+b,\ -b,\ b+c).
\]
This is an identity of integer coefficient lists; the supplementary calculation reconstructs the rows and compares every coefficient, including the zero imaginary component. Example~\ref{ex:contractionentry} shows one internal-colour contribution to the reconstruction. All other terms are enumerated by the same rule, and the final output inversion selects the two crossing coefficients.

Both coefficients on the left vanish for a first new vector, because $L(v)\in U_6$. The denominator is positive for $x\geq0$. The three polynomials on the right have nonnegative coefficients and positive constant terms. Hence the right side is strictly positive unless $s=t=0$.
\end{proof}
At $N=7$ the displayed form is
\[
               19188s^2+3672(s-t)^2+620t^2
       =\begin{pmatrix}s&t\end{pmatrix}
          \begin{pmatrix}22860&-3672\\-3672&4292\end{pmatrix}
          \begin{pmatrix}s\\t\end{pmatrix}.
\]
The displayed linear combination of the two necessary equations is therefore positive on every nonzero real pair $(s,t)$.

\subsection{The primitive characters}
Let $Q_1$ be the orbit Fourier basis for character $j=1$, in the orbit order recorded in Appendix~\ref{sec:arithmetic}. Its entries belong to $\mathbb Z[\zeta_7]$. On the three symmetric monomials of two coordinates, form the rows belonging to
\[
                  q=\word{000101},\quad\word{001001},\quad\word{001010}
\]
in $L$.

\begin{prop}[Primitive seven-point rank calculation]\label{prop:sevenprimitive}
For every integer $x\geq0$, these three doubled quadratic rows form an invertible $3\times3$ matrix over $\mathbb Q(\zeta_7)$. The coefficient of $1$ in its determinant, in the basis $1,\zeta_7,\ldots,\zeta_7^5$, is strictly negative. A degree bound for that coefficient is $25$.
\end{prop}
\begin{proof}
The row construction is \eqref{eq:rowconstruction}, followed by the coefficient inversion. The basis checks are the rotation equations, orbit dimension and a nonzero independence minor. The determinant component is reconstructed by exact interpolation as explained in Appendix~\ref{sec:arithmetic}. Its degree in $x$ is bounded by the sum of column degrees.

For the negative of that component the value and successive forward differences at $x=0$ are positive or nonnegative, with the value strictly positive. For a polynomial $f$ of degree at most $D$,
\begin{equation}\label{eq:newton}
                    f(b+s)=\sum_{a=0}^D\binom{s}{a}\Delta^a f(b)
                         \quad(s=0,1,\ldots).
\end{equation}
Thus the finite list of $26$ differences proves the assertion at all nonnegative integers. The supplementary program checks every exact division and sign in this determinant calculation. The remaining five nontrivial characters are field conjugates of this rank assertion.
\end{proof}
Since all three necessary equations vanish, full rank forces both coordinate squares to vanish. This excludes every nontrivial character. For redundancy, the verifier also checks a three-row fixed-character minor: its negative constant component has degree bound $25$, has a positive-difference tail beginning at $x=4$, and is nonzero at $x=0,1,2,3$. Proposition~\ref{prop:sevenidentity} already supplies a more readable proof for that character.

\subsection{Six colours}
There is one missing seven-point pattern at $N=6$. In the fixed block its moment relation is $14(s+t)=0$; in each primitive block it vanishes identically.
\begin{prop}[Seven points with six colours]\label{prop:seven6}
On the physical fixed block $t=-s$, the coefficient of order two at $X=6$ of the first doubled row, for $q=\word{000101}$, is $13376s^2$. On a primitive block the first three specialised rows have rank three after evaluation in $\mathbb F_{1009}$ at a primitive seventh root. Hence $X_7=0$ at $N=6$.
\end{prop}
\begin{proof}
The input relations and rows are obtained by Proposition~\ref{prop:taylor}. Six-point outputs have no missing patterns here, so no output quotient is needed. The fixed form is nonzero on the one-dimensional real input kernel. In the primitive block a nonzero minor modulo $1009$ is a nonzero algebraic integer before reduction. Galois conjugacy covers all primitive seventh roots. The two exceptional calculations are identified in Appendix~\ref{sec:arithmetic}.
\end{proof}
The physical scale in this proposition is $720^2$, which is nonzero. Thus $F_7=U_7$ at every $N\geq6$.

\section{The eighth moment}\label{sec:eight}

Assume agreement through seven. The stable character dimensions of $E_8$, ordered by $j=0,\ldots,7$, are
\[
                              14,\ 5,\ 10,\ 5,\ 12,\ 5,\ 10,\ 5.
\]
The seven-output operation $G$ first excludes every nontrivial character. That conclusion for the whole excess space then supplies further equations from $S$ and $B$.

\subsection{Nontrivial characters in the stable range}
Let $x=N-8$. Order the $448$ crossing partitions of seven points lexicographically as restricted-growth words. Denote the five-dimensional Fourier basis for $j=1$ by $Q_{8,1}$ and the reflection-fixed bases for $j=2,4$ by $Q_{8,2},Q_{8,4}$. Their orbit conventions and data are recorded in Appendix~\ref{sec:arithmetic}. The latter bases have entries in $\mathbb Z[\ii]$. Let $A_r(x)$ list the doubled real and imaginary component matrices of $\alpha_q(G(u))$, in that order for each successive $q$, where $u=\fall N8v$.

\begin{prop}[Nontrivial stable characters at eight]\label{prop:eightnontrivial}
For all integers $N\geq8$, the equations $\alpha_q(G(u))=0$ exclude nonzero vectors in every nontrivial character of $X_8$. More precisely:
\begin{enumerate}
\item On character $j=1$, the zero-based rows
\[
 0,1,2,3,9,10,11,12,15,16,17,19,33,34,35
\]
form an invertible $15\times15$ matrix on the symmetric monomials. The coefficient of $\zeta_8$ in its determinant is nonzero at $x=0$ and negative at every integer $x\geq1$, with degree bound $144$.
\item On characters $j=2,4$, the combinations
\begin{equation}\label{eq:positivefamily}
                          H_j(x)=\sum_r a_r(1+x)^{e_r}A_r(x)
\end{equation}
of the eighth-degree coefficient lists $\mathfrak G_j$ are positive definite for, respectively, $x\geq47$ and $x\geq60$. The finite parts of $\mathfrak G_j$ specify positive-definite constant combinations at every smaller integer $x\geq0$.
\end{enumerate}
\end{prop}
\begin{proof}
The matrices are constructed by \eqref{eq:rowconstruction}; $G(v)\in F_7=U_7$ supplies every necessary equation. The rank assertion follows from the field-component calculation of Proposition~\ref{prop:sevenprimitive}, with the displayed larger minor. Its negative component has a positive initial value and nonnegative forward differences at $1$; the separate value at $0$ is nonzero. Its Galois conjugates cover $j=3,5,7$.

For the real forms, Sylvester's criterion reduces positivity to leading principal minors. At each tail start the initial value is positive and all forward differences, up to the proved degree bound, are nonnegative. At each finite parameter, all leading minors of its listed combination are positive. The degree bound for a leading block of size $r$ is $r$ times its maximum entry degree. It may exceed the actual degree, which is harmless. No approximate interpolation is used.

The data coverage is:
\begin{center}
\begin{tabular}{@{}crrrr@{}}\toprule
$j$&Dimension&Nonzero tail terms&Tail begins at $N$&Finite combinations\\\midrule
2&10&25&55&6\\
4&12&18&68&8\\\bottomrule
\end{tabular}
\end{center}
The finite parameter lists have union exactly $\{0,\ldots,46\}$ and $\{0,\ldots,59\}$ in $x$, respectively. Some individual lists are not intervals; the verifier checks the actual lists, not just their endpoints. Every leading minor is reconstructed from the stated integer weights; Appendix~\ref{sec:arithmetic} gives the correspondence between these matrices and the supplementary data. A positive combination cannot vanish on a nonzero real coordinate vector. Character $6$ follows by conjugating the real-data equations for character $2$.
\end{proof}

\subsection{Nontrivial characters with six or seven colours}
Insert each basis into the missing-pattern matrix and impose \eqref{eq:physical}. The specialised rows mean the coefficient of order two at $X=N$, as in Proposition~\ref{prop:taylor}.
\begin{prop}[Exceptional nontrivial characters at eight]\label{prop:eightsmallnontrivial}
For $N=6,7$, the specialised seven-output equations exclude every nontrivial character of $X_8$.
For $j=2,4$, the exceptional weights $\mathfrak G_{N,j}$ annihilate all output ambiguity columns and define a positive-definite form on the missing-pattern input kernel. Its dimensions are $8,10$ at $N=6$, and $10,12$ at $N=7$, respectively.
For an odd primitive character the augmented equation matrix has full column rank $16$ at $N=6$ and $15$ at $N=7$.
\end{prop}
\begin{proof}
For the real blocks let $M$ be the missing-input matrix after substitution of the character basis. Split real and imaginary components and take an exact rational kernel basis $K$. Write $\lambda$ for the supplied row weights and $Q$ for their combination of specialised doubled matrices. The two exact assertions are
\[
                              \lambda^{\mathsf T}A=0,
                              \qquad K^{\mathsf T}QK>0.
\]
The first is checked for both real and imaginary output components. The second follows from positive integer leading minors, after the denominators of each column of $K$ are cleared by positive factors. Lemma~\ref{lem:quotient} and Proposition~\ref{prop:taylor} show that this is a necessary equation on actual tensors. This is the exceptional positive-form assertion in Appendix~\ref{sec:arithmetic}.

For a primitive block, let $z$ be its five coordinates and let $\nu(z)$ be the vector of symmetric monomials, with off-diagonal entries $2z_iz_j$. The crossing equations on a suitable completion have the form
\[
                         F\nu(z)+A\beta=0
\]
for some missing-output values $\beta$. Adjoin every missing-input equation $(Mz)_a=0$ multiplied by every $z_i$. In the monomial convention the resulting matrix is
\[
                           \begin{pmatrix}F&A\\L&0\end{pmatrix}.
\]
At $N=7$ it has $15$ columns, and at $N=6$ it has $16$. Reduction at a primitive eighth root in $\mathbb F_{1009}$ has full column rank, as checked by the exceptional rank calculation. Therefore the algebraic matrix has full column rank, forcing $\nu(z)=0$ and hence $z=0$. All primitive embeddings are covered by nonvanishing of the same algebraic minor. The real equations cover the conjugate even character as before.
\end{proof}
This proves the exclusion for the entire excess space at both exceptional parameters. 

\subsection{Closure on the fixed character}
\begin{lemma}\label{lem:eightclosure}
If all nontrivial rotation characters of $X_8$ vanish, then
\[
                              w-T_{r^{-1}}w\in U_8\qquad(w\in F_8).
\]
\end{lemma}
\begin{proof}
Write $w=w_U+v$ orthogonally with $v\in X_8$. Rotation preserves both summands. The hypothesis gives $T_{r^{-1}}v=v$, so $w-T_{r^{-1}}w=w_U-T_{r^{-1}}w_U\in U_8$.
\end{proof}

For $v$ in the fixed character, $S(v),B(v)\in F_8$. Lemma~\ref{lem:eightclosure} therefore supplies, in the stable range, the equations
\begin{equation}\label{eq:eightclosure}
 \alpha_q(S(v))-\alpha_{r^{-1}q}(S(v))=0,\qquad
 \alpha_q(B(v))-\alpha_{r^{-1}q}(B(v))=0,\qquad q\in\HH_8.
\end{equation}
Either direction of rotation gives the same necessary family as every orbit index is used. Below the stable range, Lemma~\ref{lem:quotient} supplies intrinsic combinations of these differences.

\begin{prop}[The fixed character at eight]\label{prop:eightfixed}
After the nontrivial exclusions above, the fixed character of $X_8$ is zero at every $N\geq6$.
In the stable range append to the $896$ real/imaginary $G$ rows the $132$ rows from $S$ in \eqref{eq:eightclosure}, and then the $132$ from $B$. The fixed-character weights $\mathfrak G_0$ define positive-definite combinations on the $14$-dimensional real fixed space: one polynomial combination for $N\geq71$, and seventeen constant combinations covering every integer $8\leq N\leq70$.
At $N=7,6$, the exceptional weight lists $\mathfrak G_{7,0},\mathfrak G_{6,0}$ annihilate the ambiguity columns of each of the three output families separately and give positive-definite forms on the admissible subspaces of dimensions $13,11$.
\end{prop}
\begin{proof}
All necessary equations are now available by Lemma~\ref{lem:eightclosure}. The polynomial combination has $22$ nonzero terms. Positivity is certified by positive initial leading minors and nonnegative forward differences at $x=63$, using degree bounds as in Proposition~\ref{prop:eightnontrivial}. The finite lists cover exactly $x=0,\ldots,62$. The exceptional assertions are verified after rational kernel restriction and Taylor specialisation.

For an explicit block of one of these positive forms, the fixed-character combination at $N=8$, divided by two, has top left block
\[
  \begin{pmatrix}
   258145214048&-61732452568\\
   -61732452568&50192514068
  \end{pmatrix},
\]
whose determinant is $9146061587630741432640$. The supplementary program verifies all fourteen leading minors of the full matrix. The matrix is built from $G,S,B$ in that order, with the exact correspondence in Appendix~\ref{sec:arithmetic}.
A nonzero real vector would make every row vanish while making their combination positive, a contradiction.
\end{proof}

At $N=8$ the auxiliary data give a positive-definite symmetric matrix $W$ orthogonal, in trace pairing, to all $896$ $G$ component matrices on the fixed block. Thus the span of those matrices contains no positive-definite matrix: if $H>0$ were in that span, then $\tr(WH)>0$, contrary to orthogonality. This supplementary assertion is checked by exact leading minors and zero products. 

\begin{cor}\label{cor:eight}
For every $N\geq6$, agreement through six implies agreement through eight.
\end{cor}
\begin{proof}
Section~\ref{sec:seven} proves the seventh step. Propositions~\ref{prop:eightnontrivial} and \ref{prop:eightsmallnontrivial} exclude all nontrivial eighth characters. Only then apply Lemma~\ref{lem:eightclosure} and Proposition~\ref{prop:eightfixed}. Fourier decomposition and the reflection-fixed argument exhaust every possible excess vector.
\end{proof}

\section{Reduced operators on consecutive legs}\label{sec:reduced}

Assume agreement through eight and consider a possible first difference at nine. Bending a new fixed vector and composing with its adjoint determines a lower-degree operator.

For $r\geq1$ let $W_r\subseteq H^{\otimes r}$ be the common kernel of $S_x$, $1\leq x\leq r$, and $M_{x,x+1}$, $1\leq x<r$, on a \emph{linear} row. Write $P_r$ for the orthogonal projection onto $W_r$ and $d_r=\dim W_r$.

\begin{lemma}[The reduced operator]\label{lem:reduced}
Suppose $F_l=U_l$ for $l<k$ and $v\in X_k$. For $2r<k$, define
\[
        T:H^{\otimes(k-r)}\longrightarrow H^{\otimes r},
                           \qquad T_{a,I}=v_{aI^{\rm rev}}.
\]
If $v\ne0$, then $d_r>0$ and
\begin{equation}\label{eq:reduced}
                             TT^*=\frac{\|v\|^2}{d_r}P_r.
\end{equation}
The same identity holds for any $r$ consecutive cyclic positions.
\end{lemma}
\begin{proof}
Bending the last $k-r$ legs of $v$ gives $T=\operatorname{rot}_R^{k-r}(v)$, with the displayed matrix entries. Its domain and codomain record the reversal in the bent boundary. Closure under composition and adjoint gives
\[
                         TT^*\in\homc{\CC}{r}{r}.
\]
Bending the upper row identifies this space with $F_{2r}$. Since $2r<k$, this equals $U_{2r}$, and bending back shows that $TT^*$ is a linear combination of non-crossing $(r,r)$ partition maps.

The entry formula is
\[
                         (TT^*)_{a,b}=\sum_I v_{aI}\overline{v_{bI}},
\]
after renaming the reversed summation word. Thus this is the usual reduced operator on the first $r$ legs, with trace $\|v\|^2$.

Every deletion or adjacent merge within those $r$ positions annihilates $v$, by Lemma~\ref{lem:lower}. It therefore annihilates each column of $T$, so $\operatorname{ran}(TT^*)\subseteq W_r$. For other consecutive positions apply the same argument to a rotation of $v$.

Every nonidentity non-crossing $(r,r)$ partition map vanishes on $W_r$, as follows. If an upper point is a singleton, the map factors through its deletion. If two adjacent upper points share a block, it factors through their merge. Both factors vanish on $W_r$.

Suppose two upper points in a common block are not adjacent, and choose a same-block pair with minimal separation in the upper row. Non-crossing forces every point strictly between that pair to belong to a block entirely inside that interval. None of those interior blocks can contain two points, by the minimality of the pair. Thus there is an upper singleton and the first case applies. Finally suppose all upper points are in different blocks and none is a singleton. Each of the $r$ blocks must then meet the lower row. There are exactly $r$ lower points, so these blocks are pairings, one upper to one lower. The only non-crossing through-pairing is the identity.

It follows that the restriction of $TT^*$ to $W_r$ is $\lambda\id$. Since $TT^*$ is self-adjoint and its range is in $W_r$, it vanishes on $W_r^\perp$. Hence it is $\lambda P_r$. Taking traces gives \eqref{eq:reduced}; nonzero trace implies $d_r>0$.
\end{proof}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=.75cm,thick]
\draw (0,0) rectangle (2.6,1.3);
\draw (5,0) rectangle (7.6,1.3);
\node at (1.3,.65){$T$}; \node at (6.3,.65){$T^*$};
\draw (-.8,.65)--(0,.65); \node[left] at (-.8,.65){$a$ ($r$ legs)};
\draw (2.6,.65)--(5,.65); \node[above] at (3.8,.65){$I$ ($k-r$ legs)};
\draw (7.6,.65)--(8.4,.65); \node[right] at (8.4,.65){$b$ ($r$ legs)};
\node at (3.8,-.65){$\displaystyle\sum_I v_{aI}\overline{v_{bI}}
                                   =\frac{\|v\|^2}{d_r}(P_r)_{a,b}$};
\end{tikzpicture}
\caption{Bending and composing a vector with its adjoint. The internal order is reversed on bending and disappears after the common summation word is renamed.}\label{fig:reduced}
\end{figure}

\begin{cor}\label{cor:observable}
Under these hypotheses, for every ordinary matrix $A$ on $H^{\otimes r}$,
\begin{equation}\label{eq:observable}
        \langle v,(A\otimes I)v\rangle
                      =\frac{\tr(AP_r)}{d_r}\|v\|^2.
\end{equation}
\end{cor}
\begin{proof}
Take the trace of \eqref{eq:reduced} against $A$.
\end{proof}
The observable $A$ can be any collision projection, flip or individual-entry matrix: the trace pairing in the proof uses the equality of ordinary matrices in \eqref{eq:reduced}.

\subsection{Dimensions and elementary projection estimates}
The defining $2r-1$ constraints for $W_r$ each have rank at most $N^{r-1}$. Therefore
\begin{equation}\label{eq:coarsedim}
                       d_r\geq N^{r-1}(N-2r+1).
\end{equation}
A sharper estimate begins in $K^{\otimes r}$, where $K=\ker\eta^*$ has dimension $N-1$. Each remaining merge has image dimension at most $N(N-1)^{r-2}$, so
\begin{equation}\label{eq:Lr}
               d_r\geq L_r:=(N-1)^r-(r-1)N(N-1)^{r-2}.
\end{equation}
The uses of this estimate below have $L_r>0$.

At two points, identify tensors with matrices. Then $W_2$ consists of matrices with zero diagonal and all row and column sums zero. Its symmetric part has dimension $N(N-3)/2$: the $N$ row-sum conditions on the edge variables are independent for $N\geq3$, since a relation would have coefficients $a_i+a_j=0$ on every edge, forcing all $a_i=0$. In the skew-symmetric part the row-sum map has rank $N-1$, giving dimension $(N-1)(N-2)/2$. Hence
\begin{equation}\label{eq:d2}
                           d_2=N^2-3N+1.
\end{equation}
The diagonal entries of $P_2$ on ordered unequal pairs are all
\[
                            g_N=\frac{N^2-3N+1}{N(N-1)},
\]
by permutation invariance and trace. The diagonal of $P_K$ is $(N-1)/N$. Finally,
\[
                 P_3\leq P_2\otimes P_K,\qquad
                 P_4\leq P_2\otimes P_2
\]
in the positive-semidefinite order, since the corresponding inclusions of subspaces hold. These estimates retain enough information about the kernels to improve the boundary parameters.

\section{Counting and the full collision form at nine}\label{sec:large}

\subsection{A probability distribution from a fixed vector}
Take $v\in X_k$ of norm one, with $k=9$ and agreement at all lower degrees. Use $|v_{\mathbf i}|^2$ as a probability distribution on words $\mathbf i\in\{1,\ldots,N\}^k$. Its support has unequal cyclic neighbours, since every cyclic merge annihilates $v$.

On a word let $D$ be its number of colours, let $S$ count positions whose colour occurs only once, and put
\[
                       Z_t=\sum_{a\in\mathbb Z/k}
                                     \mathbf1_{\{i_a=i_{a+t}\}}.
\]
Thus $Z_2,Z_3$ count short repeated pairs, with the displayed orientation. For this cycle length each such unordered pair is counted once for its relevant distance.

On $r$ consecutive positions the diagonal endpoint-equality projection has rank $N^{r-1}$. By \eqref{eq:reduced}, its expectation is at most $N^{r-1}/d_r$. Using \eqref{eq:coarsedim} with $r=3,4$ gives, for $N>7$,
\begin{equation}\label{eq:short}
                         \ee Z_2\leq\frac{k}{N-5},\qquad
                         \ee Z_3\leq\frac{k}{N-7}.
\end{equation}

\begin{lemma}[Singletons]\label{lem:singleton}
If $N>k-1$, then
\begin{equation}\label{eq:singleton}
                    (2N-k-2)\ee S\leq k(k-4)+2\ee Z_2.
\end{equation}
\end{lemma}
\begin{proof}
Fix all positions except $a$. Let $b$ be the number of colours in the fixed positions, and $t\in\{1,2\}$ the number of different colours at the two neighbours. Relabelling invariance makes the entries with each of the $N-b$ fresh colours equal to one complex number $f$. The $t$ neighbouring colours have zero entries. Denote the other $b-t$ entries by $g_j$. The singleton capping $S_a v=0$ says
\[
                              (N-b)f=-\sum_jg_j.
\]
By Cauchy--Schwarz,
$(N-b)^2|f|^2\leq(b-t)\sum_j|g_j|^2$. On a fibre of positive total mass this implies
\[
 \pr(a\hbox{ is singleton}\mid\hbox{other labels})
      \leq\frac{b-t}{N-t}
      \leq\frac{b-2+\mathbf1_{\{t=1\}}}{N-2}.
\]
The assumption $N>k-1$ ensures $N>b$, including on every such fibre.

Average and sum over $a$. On a full word $b=D-\mathbf1_{\{a\text{ singleton}\}}$, and the sum of $\mathbf1_{\{t=1\}}$ is $Z_2$. Rearrangement gives
\[
                            (N-1)\ee S\leq k\ee D-2k+\ee Z_2.
\]
Since every nonsingleton block has size at least two, $2D\leq k+S$. Substitution gives \eqref{eq:singleton}.
\end{proof}

\subsection{The odd-cycle obstruction}
\begin{lemma}\label{lem:oddcycle}
On every proper cyclic equality pattern of nine positions,
\begin{equation}\label{eq:oddcycle}
                                 1\leq S+\tfrac12(Z_2+Z_3).
\end{equation}
\end{lemma}
\begin{proof}
If $S\geq1$ there is nothing to prove. Otherwise some block has at least three positions, since nine is odd. Choose three occurrences in cyclic order. Their three circular gaps are at least two. Two gaps cannot both be at least four, since the total would then be at least ten. Hence at least two gaps are two or three. They yield two distinct short repeated pairs.
\end{proof}

\begin{prop}[The infinite ninth-degree range]\label{prop:tail9}
A first difference at degree nine is impossible for every integer $N\geq38$.
\end{prop}
\begin{proof}
Equations~\eqref{eq:short}--\eqref{eq:oddcycle} would imply
\[
 1\leq \frac{45+18/(N-5)}{2N-11}
                      +\frac12\left(\frac9{N-5}+\frac9{N-7}\right).
\]
At $N=38$ the right side is $21771/22165<1$. Every reciprocal factor decreases and each denominator is positive and increasing thereafter, so the entire right side decreases for real $N\geq38$. 
\end{proof}

For the boundary and the finite collision forms use the sharper estimates
\begin{equation}\label{eq:sharper}
 \alpha_N=\frac{N(N-1)g_N(1-1/N)}{L_3},\qquad
 \beta_N=\frac{N(N-1)(N-2)g_N^2}{L_4}.
\end{equation}
Indeed, an endpoint collision on a proper triple has pattern $aba$, with $N(N-1)$ choices, and the diagonal bound from $P_2\otimes P_K$ is $g_N(1-1/N)$. On a proper quadruple it has pattern $abca$, with three distinct colours, and $N(N-1)(N-2)$ choices. The bound from $P_2\otimes P_2$ is $g_N^2$. Divide by $d_3,d_4$ and use \eqref{eq:Lr}. Thus
\begin{equation}\label{eq:sharpbounds}
                             \ee Z_2\leq k\alpha_N,\qquad
                             \ee Z_3\leq k\beta_N
\end{equation}
whenever $L_3,L_4>0$.

\begin{prop}[The boundary at $37$]\label{prop:boundary9}
There is no first ninth-degree difference at $N=37$.
\end{prop}
\begin{proof}
Substituting \eqref{eq:sharpbounds} into the singleton bound and the odd-cycle inequality gives
\[
 1\leq\frac{45+18\alpha_{37}}{63}
                  +\frac92(\alpha_{37}+\beta_{37})
        =\frac{377025535931}{388851974784}<1.
\]
All quantities are rational, and the denominator and both lower dimension bounds are positive.
\end{proof}

\subsection{Retaining all 307 coordinates}
For $14\leq N\leq36$ the preceding probability estimate alone is insufficient. The collision expectation can be computed from the complete dual-coordinate vector $y\in\cc^{307}$. Put
\[
 a_p=\frac{\fall N9}{\fall N{|p|}},\qquad z(p)=Z_2(p)+Z_3(p),\qquad
 b_N=9(\alpha_N+\beta_N).
\]
The two real symmetric matrices
\begin{equation}\label{eq:collisionmatrices}
                  A_N=\sum_{p\in P(9)}a_p\,m_p^{\mathsf T}m_p,
 \qquad B_N=\sum_{p\in P(9)}a_pz(p)\,m_p^{\mathsf T}m_p
\end{equation}
satisfy
\[
   y^*A_Ny=\fall N9\|v\|^2,\qquad
   y^*B_Ny=\fall N9\sum_{\mathbf i}(Z_2+Z_3)(\mathbf i)|v_{\mathbf i}|^2.
\]
For example, the physical contribution of one pattern $p$ to the norm is
$|m_py|^2/\fall N{|p|}$; multiplying by $\fall N9$ gives exactly its summand in $A_N$. A nonzero first new vector must therefore satisfy
\begin{equation}\label{eq:collisionnecessary}
                              y^*(B_N-b_NA_N)y\leq0.
\end{equation}

\begin{prop}[Positive collision matrices]\label{prop:collision}
For every integer $14\leq N\leq36$, the matrix $B_N-b_NA_N$ is positive definite on $\cc^{307}$. Consequently there is no first ninth-degree difference at any of these parameters.
\end{prop}
\begin{proof}
Generate each refinement $p$ of $q\in\HH_9$ by partitioning the individual blocks of $q$. This produces $3407$ distinct rows $m_p$ with nonzero entries. Group their contributions to \eqref{eq:collisionmatrices} by $|p|$, before multiplication by $a_p$. The resulting tables are integer matrices; their multiplication bounds are checked before machine-integer accumulation.

At each of the $23$ parameters, clear the positive denominator of $b_N$. The exact integer algorithm below verifies all $307$ successive positive pivots of the cleared matrix; the corresponding construction is identified in Appendix~\ref{sec:arithmetic}. Its matrix is defined entirely by \eqref{eq:collisionmatrices}, with no searched weights.

The rounding in the algorithm gives a lower matrix bound. Start with $2^{24}$ times the cleared matrix. At a positive pivot write it as
$\left(\begin{smallmatrix}a&c^{\mathsf T}\\c&D\end{smallmatrix}\right)$,
where $D$ has size $m$. Replace it by
\begin{equation}\label{eq:schur}
                      D-\lceil cc^{\mathsf T}/a\rceil-mI_m.
\end{equation}
The entrywise error of the ceiling is symmetric and lies in $[0,1)$, so adding $mI_m$ to it is positive semidefinite by row dominance. Thus \eqref{eq:schur} is a lower bound for the exact Schur complement. Positive pivots down to the last entry prove positive definiteness by backward induction. All arithmetic after the initial bounded tables uses arbitrary integers.

This finite assertion is checked at every $N$ in the stated interval, with a separate completion line for each parameter. A real symmetric positive-definite matrix is also positive definite on complex vectors, contradicting \eqref{eq:collisionnecessary}.
\end{proof}
Together, Propositions~\ref{prop:tail9}, \ref{prop:boundary9} and \ref{prop:collision} settle every $N\geq14$. The smaller parameters require more detailed four-leg measurements.

\section{Four-leg measurements at the finite parameters}\label{sec:fourlegs}

For a first new vector at degree nine, Lemma~\ref{lem:reduced} fixes the reduced operator on four consecutive legs. The collision test used two diagonal sums of that operator. Its individual permutation-invariant entries give further equations. Throughout this section $6\leq N\leq13$.

\subsection{The observables}
Call a four-letter word \emph{proper} when its three linear neighbouring pairs are unequal. The first and last letters may agree, so $0120$ is proper. Let $p$ be a proper restricted-growth word, and let $w$ be a four-letter word such that the concatenation $pw$ is canonical. Define the ordinary matrix $A_{p,w}$ on $H^{\otimes4}$ by
\[
           (A_{p,w})_{a,b}=\mathbf1_{\{\ker(ab)=pw\}}.
\]
Put
\[
                \tau_N(p,w)=\frac{\tr(A_{p,w}P_4)}{d_4}.
\]
The necessary equation is
\begin{equation}\label{eq:local}
 Q_{p,w}(v):=\langle v,(A_{p,w}\otimes I)v\rangle
                                    -\tau_N(p,w)\|v\|^2=0.
\end{equation}
For a non-self-adjoint $A_{p,w}$ this is a complex equation: both its real and imaginary parts vanish.

\begin{example}
Take $p=0120$ and $w=0132$. The observable connects a left four-tuple of type $abca$ to a right one of type $abdc$, with $a,b,c,d$ distinct. Its trace against $P_4$ is
\[
                         \fall N4(P_4)_{0132,0120}.
\]
This is one matrix entry times the number of relabellings. The suffix of the nine-letter input can reuse any of these colours or introduce others.
\end{example}

\subsection{Constructing the projection columns}
There are five proper four-point patterns:
\[
                       0101,\quad0102,\quad0120,\quad0121,\quad0123.
\]
All other basis vectors lie in the range of an adjacent-equality projection, so their $P_4$ columns are zero. For one of these five patterns $p$, distinguish its $b=|p|$ colours and work on orbits of the permutations fixing those colours. A word in this orbit model uses the distinguished colours $0,\ldots,b-1$ and canonically introduced new colours. This is a finite rational model for vectors invariant under that stabilizer.

Let $E_1,E_3,E_5,E_7$ average one tensor position over all $N$ labels, and let $E_2,E_4,E_6$ impose equality of its two neighbouring positions. These are orthogonal projections and
\[
                       W_4=\bigcap_{i=1}^7\ker E_i.
\]
In the orbit model a new replacement label has multiplicity $N-c$, where $c$ is the number of colours already distinguished by the other positions and the fixed colours. Thus all seven matrices can be applied exactly using rational arithmetic.

Define rational numbers and candidate operators by
\[
 t_1=1,\quad t_{i+1}=(1-t_i/N)^{-1},\qquad
 L_1=I,\quad L_{i+1}=L_i-t_iL_iE_iL_i\quad(1\leq i\leq7).
\]
For $z=L_8e_p$, the following finite rational calculation identifies the proposed column with the orthogonal projection.

\begin{prop}[Exact four-leg columns]\label{prop:projection}
For every $N=6,\ldots,13$ and each of the five proper patterns $p$, the rational column constructed above satisfies $E_i z=0$ for all $i=1,\ldots,7$. It is therefore $P_4e_p$.
The resulting trace is
\[
                             d_4=N^4-7N^3+15N^2-10N+1
\]
at all eight parameters.
\end{prop}
\begin{proof}
By induction, the range of $I-L_i$ is contained in the sum of the ranges of $E_1,\ldots,E_{i-1}$: in $L_iE_iL_i$, the leftmost $L_i$ changes the range of $E_i$ only by vectors in that earlier sum. Hence $e_p-z\in W_4^\perp$, regardless of the multipliers. Direct rational application of all seven $E_i$ gives $E_i z=0$ in every stated case. These are the forty exact column assertions identified in Appendix~\ref{sec:arithmetic}. They imply $z\in W_4$, which proves $z=P_4e_p$ by the orthogonal decomposition.

Permutation covariance transports the five representative columns to every proper word. Taking the trace gives
\[
                d_4=\sum_{p\text{ proper}}\fall N{|p|}(P_4)_{p,p}.
\]
The displayed polynomial values are checked at the eight specified integers. The additional norm identity
$\|P_4e_p\|^2=(P_4)_{p,p}$ is checked with exact orbit multiplicities by the separate projection audit.
\end{proof}
In particular the values at $N=6,7,8,9$ are $265,666,1393,2584$. Positivity of $d_4$ and every rational denominator used here is explicit.

For a general observable the trace is now
\begin{equation}\label{eq:traceentry}
           \tr(A_{p,w}P_4)=\fall N{|pw|}(P_4)_{w,p}.
\end{equation}
This fixes the transpose convention: the matrix entry is the $w$ entry of the column with input $p$.

\subsection{From equality-pattern counts to the form matrix}
Set
\[
                             s_N=\fall N{\min(N,9)}.
\]
For a realisable nine-point pattern $h$ with $r=|h|$, its contribution to
$s_N\|v\|^2$ is
\[
                         \frac{s_N}{\fall Nr}|m_hy|^2.
\]
Hence the scaled norm matrix is
\begin{equation}\label{eq:normsmall}
                  G_N=\sum_{\substack{h\in P(9)\\|h|\leq N}}
                        \frac{s_N}{\fall N{|h|}}m_h^{\mathsf T}m_h.
\end{equation}
All coefficients are nonnegative integers.

To build the other term in \eqref{eq:local}, fix a realisable left pattern $h$ whose first four positions have type $p$. Realise the new labels of $w$ relative to \emph{all} colours of $h$. A realisation yields a right full pattern $h'$ and an integer multiplicity $n$. The sum over all actual left words contributes a factor $\fall N{|h|}$, which cancels the left denominator in \eqref{eq:physicalinverse}. The resulting matrix summand is
\begin{equation}\label{eq:localmatrix}
                     n\,\frac{s_N}{\fall N{|h'|}}\,
                                       m_h^{\mathsf T}m_{h'}.
\end{equation}
This is the matrix for the sesquilinear expression with the conjugate on the left input. A right pattern needing more than $N$ colours has multiplicity zero and is omitted.

For an integer-weighted observable $A=\sum c_{p,w}A_{p,w}$, write $\tau_N(A)=a/d$ in lowest terms with $d>0$. Equations~\eqref{eq:normsmall}--\eqref{eq:localmatrix} give an integer matrix
\[
                    M_N(A)=d\,L_N(A)-aG_N
\]
such that
\begin{equation}\label{eq:Mn}
                        y^*M_N(A)y=d\,s_N\,Q_A(v).
\end{equation}
Every clearing factor is positive. The unsymmetrised matrix retains both the real and imaginary measurements.

\begin{prop}[Full-space four-leg positivity]\label{prop:fullfour}
For $N=11,12,13$, let $A_N$ be the observable with the integer weights $\mathfrak L_N$ (Appendix~\ref{sec:arithmetic}). Put $M=M_N(A_N)$ and let $P$ be the permutation of moment coordinates induced by rotation. Form the unnormalised sum
\[
\mathscr L_N=\sum_{a=0}^8(P^a)^{\mathsf T}(M+M^{\mathsf T})P^a.
\] The resulting integer $307\times307$ matrix is positive definite. The lists contain respectively $65,51,51$ weighted observables. Hence a first ninth-degree difference is impossible at these three parameters.
\end{prop}
\begin{proof}
Every interval of four consecutive positions has the prescribed reduced operator. Therefore every rotated equation \eqref{eq:Mn} is necessary. Adding its conjugate corresponds to replacing the real matrix $M$ by $M+M^{\mathsf T}$, whose quadratic form is twice the real part. Summing the nine rotations still gives a vanishing form on a putative fixed vector. In particular $y^*\mathscr L_Ny$ is twice the sum of the nine real measurements after their common positive scaling. The stored matrix is this unnormalised sum.

The supplementary program reconstructs the columns, traces and equality-pattern counts from the weights $\mathfrak L_N$, takes the nine conjugates by the rotation permutation, and applies the lower Schur-complement procedure \eqref{eq:schur}. Every one of the $307$ pivots is positive at each parameter. This contradicts necessary vanishing on a nonzero vector, and applies equally to complex coordinates.
\end{proof}
A separate direct complex-valued check independently compares the physical sum for the observable of the example with the reconstructed matrix. It gives the non-real value $48049920-8575560\ii$ on its specified test input. Its nonzero imaginary part also checks the conjugation convention.

\section{Characters and eight-output equations at nine}\label{sec:characters}

\subsection{The real forms and their bases}
There is one length-one orbit in $\HH_9$, three length-three orbits and thirty-three length-nine orbits. The complex dimensions for $j=0,\ldots,8$ are consequently
\[
                            37,33,33,36,33,33,36,33,33.
\]
On an allowed orbit let $f$ have entries
$f_{r^{-a}q}=\zeta_9^{aj}$ and zero elsewhere. If reflection maps this orbit to a different one, use
\[
                                  f+\overline{T_s}(f),\qquad \ii(f-\overline{T_s}(f)).
\]
Their supports together are the paired orbits. If the orbit is self-reflected, use $f+\overline{T_s}(f)$ alone. The latter is nonzero: its scalar factor could vanish only if a ninth root were $-1$. On a pair of distinct orbits these two columns are linearly independent over $\rr$: a real combination has coefficient $a+\ii b$ on the first orbit. Different orbit pairs have disjoint supports. The orbit dimension count therefore proves completeness of each real form fixed by $\overline{T_s}$.

Write the resulting basis matrix as $Q_j=X_j+\ii Y_j$. A vector in that real form is $y=Q_jt$ with $t\in\rr^{d_j}$. For a real matrix $M$,
\begin{align}
 \Re(y^*My)&=t^{\mathsf T}(X_j^{\mathsf T}MX_j+
                                      Y_j^{\mathsf T}MY_j)t,\label{eq:realM}\\
 \Im(y^*My)&=t^{\mathsf T}(X_j^{\mathsf T}MY_j-
                                      Y_j^{\mathsf T}MX_j)t.\label{eq:imagM}
\end{align}
If $A$ combines the real equations and $B$ combines the imaginary equations, their sum is represented by
\begin{equation}\label{eq:charform}
               X_j^{\mathsf T}(AX_j+BY_j)
                          +Y_j^{\mathsf T}(AY_j-BX_j).
\end{equation}
Equivalently it is the real part of $y^*(A-\ii B)y$. Adding the transpose gives the doubled symmetric convention. 

At $N<9$, let $R_N$ be the matrix of the rows $m_p$ for missing patterns. Add to $A$ the positive multiple
\begin{equation}\label{eq:penalty}
              10^6(1+\max|A_{ab}|+\max|B_{ab}|)\,R_N^{\mathsf T}R_N.
\end{equation}
It vanishes identically on every realisable input by \eqref{eq:physical}. A positive form on the full real coordinate block after this addition therefore proves the required positivity on the block satisfying the missing-pattern relations. There are $1,37,499$ missing patterns at $N=8,7,6$ in the full nine-point partition space; the corresponding rows may be linearly dependent.

\subsection{An eight-output contraction}
Write $A,B$ for words of length three and $I$ for a word of length four. Define
\begin{equation}\label{eq:W}
           W(v)_{sAtB^{\rm rev}}
                   =\sum_Iv_{sAtI}\overline{v_{sBtI}}.
\end{equation}
This belongs to $F_8$. Indeed $P_4(v,\overline{T_s}(v))$ has boundary
\[
                              s\,A\,t\,t'\,B^{\rm rev}\,s'.
\]
The merges $M_{5,6}$ and then $M_{9,1}$ give $W(v)$ with the displayed boundary: the first identifies $t,t'$, and the second identifies $s,s'$ and places the retained label first. Both are Tannaka--Krein operations. Agreement through eight gives $W(v)\in U_8$.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=.63cm,thick]
\draw[rounded corners,fill=black!3] (0,.4) rectangle (1.3,5.3);
\draw[rounded corners,fill=black!3] (4.7,.4) rectangle (6,5.3);
\node at (.65,2.8){$v$};\node at (5.35,2.8){$\overline v$};
\foreach \y/\a/\b in {4.5/a_3/b_3,3.2/a_2/b_2,1.9/a_1/b_1}{
\draw (-.7,\y)--(0,\y) (6,\y)--(6.7,\y);
\node[left] at (-.7,\y){$\a$};\node[right] at (6.7,\y){$\b$};}
\foreach \y/\i in {1.5/i_4,2.4/i_3,3.3/i_2,4.2/i_1}{
\draw (1.3,\y)--(4.7,\y);\node[above,font=\small] at (3,\y){$\i$};}
\draw (1.3,4.9)--(4.7,4.9) (3,4.9)--(3,5.9);
\fill (3,4.9) circle (1.5pt); \node[above] at (3,5.9){$t$};
\draw (1.3,.8)--(4.7,.8) (3,.8)--(3,-.25);
\fill (3,.8) circle (1.5pt); \node[below] at (3,-.25){$s$};
\end{tikzpicture}
\caption{The two retained endpoints in $W(v)$. The output boundary from $s$ is $s,a_1,a_2,a_3,t,b_3,b_2,b_1$. The four undotted internal labels are summed. The conjugate right disc is the boundary form of $\overline{T_s}(v)$ after bending.}\label{fig:W}
\end{figure}

Since $U_8$ is spanned by real tensors, the conjugate of \eqref{eq:W} also lies in $U_8$. The verifier uses that conjugate so that its matrices have the conjugate on the left factor, as in \eqref{eq:localmatrix}.

For each choice $i<j<k<l$ of four of the eight output positions, let $q$ have the crossing pairs $(i,k),(j,l)$ and all other points singleton. The coefficient test is
\begin{equation}\label{eq:fourterm}
                  W[q]-W[q_{ik}]-W[q_{jl}]+W[d],
\end{equation}
where $q_{ab}$ retains only that pair and $d$ is discrete. There are $\binom84=70$ such rows. At small $N$ take an exact rational basis of the combinations killing all missing output columns, as in Lemma~\ref{lem:quotient}. Clearing each column denominator positively gives integer tests. The numbers are:
\begin{center}
\begin{tabular}{@{}crr@{}}\toprule
$N$&Intrinsic tests&Realisable output patterns used\\\midrule
8&70&91\\
7&69&90\\
6&50&70\\\bottomrule
\end{tabular}
\end{center}
At $N=7$ only the discrete output is missing; its coefficient is one in every row, giving ambiguity rank one. At $N=8$ no output in the test family is missing. At $N=6$ there are twenty relevant missing seven-block patterns, one for each diagonal of an octagon, and the missing discrete pattern. A row is indexed by two crossing diagonals; it has coefficient $-1$ on each and $1$ on the discrete pattern. The latter column is minus half the sum of the twenty diagonal columns.

The graph whose vertices are the twenty diagonals, joined when they cross, is connected: every diagonal crosses a diameter, and the four diameters form a complete graph. It contains a triangle. If numbers $a_e$ satisfy $a_e+a_f=0$ on every edge, the triangle and connectedness force all $a_e=0$. Hence the unsigned incidence matrix has column rank twenty over $\mathbb Q$. The full ambiguity matrix has rank twenty, so its left kernel has dimension $70-20=50$. The original seventy functionals are independent because each contains its own six-block pattern with coefficient one; thus these kernel dimensions are also the numbers of independent intrinsic tests.

For each realisable output pattern, the matrix construction enumerates the $N^4$ assignments to $I$, excluding cyclic-neighbour identifications that give zero. Its input row is
\[
                       u_h=\frac{s_N}{\fall N{|h|}}m_h.
\]
It constructs the integer form of $\overline{W(s_Nv)}$. Dividing that matrix by $s_N$ puts the necessary equation on the same scale as $s_NQ_{p,w}(v)$. The positive common denominator used for combining the families includes $s_N$ explicitly.

\subsection{Complete finite character assertions}
Let $\mathfrak C_{N,j}$ denote the integer list of four-leg measurements for character $j$, and $\mathfrak E_{N,j}$ the list of intrinsic eight-output measurements when present. A four-leg record $(p,w,a,b)$ denotes $a\Re Q_{p,w}+b\Im Q_{p,w}$; an endpoint record $(r,a,b)$ denotes the same combination for the $r$th intrinsic functional applied to $\overline{W(v)}$. Appendix~\ref{sec:arithmetic} identifies their exact entries and ordering.
All the following statements refer to the ambient real basis fixed by $\overline{T_s}$, with the missing-pattern penalty \eqref{eq:penalty} when necessary. Each integer list specifies a linear combination of real and imaginary equations; the root enclosure and its error bound are given in Appendix~\ref{sec:arithmetic}. 

\begin{prop}[Nine and ten colours]\label{prop:char910}
For each $N=9,10$ and $j=0,1,2,3,4$, the linear combination specified by $\mathfrak C_{N,j}$ gives a positive-definite doubled real form from the four-leg equations \eqref{eq:local}. Its dimension is $37,33,33,36,33$, respectively. Hence every character of $X_9$ vanishes for $N=9,10$.
\end{prop}
\begin{proof}
Records $(p,w,a,b)$ weight the real equation for $A_{p,w}$ by $a$ and its imaginary equation by $b$. Construct their two integer matrices by \eqref{eq:Mn}, clear the positive least common denominator, and insert \eqref{eq:charform}. The supplementary calculation subtracts a rigorous matrix error bound from the rationally approximated basis form and checks all positive pivots by \eqref{eq:schur}. Thus the exact form is positive definite. A nonzero real-form vector cannot satisfy all necessary equations. Conjugating these real-data equations covers the partner $9-j$, so all nine characters are accounted for.
\end{proof}

\begin{prop}[Eight colours]\label{prop:char8}
At $N=8$, the integer lists $\mathfrak C_{8,1},\mathfrak C_{8,2},\mathfrak C_{8,4}$ give positive forms using only \eqref{eq:local}. For $j=0,3$, combine $\mathfrak C_{8,j}$ with $\mathfrak E_{8,j}$, using \eqref{eq:fourterm}. The resulting forms, after \eqref{eq:penalty}, are positive definite. Consequently $X_9=0$ at $N=8$.
\end{prop}
\begin{proof}
The input is precisely $\ker R_8$. The two endpoint families are intrinsic by their annihilation of the missing output columns. All equations therefore hold for an actual first new vector. Their scaling and real-form insertion are as above. The exact enclosure and lower Schur checks establish positivity on every representative block; the penalty is zero on realisable inputs. Conjugate equations cover the four partner characters.
\end{proof}

\begin{prop}[Seven colours]\label{prop:char7}
At $N=7$, for each $j=0,1,2,3,4$, combine $\mathfrak C_{7,j}$ with $\mathfrak E_{7,j}$. These give positive-definite forms after the missing-pattern penalty. Consequently $X_9=0$ at $N=7$.
\end{prop}
\begin{proof}
The input relations are all $m_py=0$ for $|p|>7$. On the output, the $69$ rows are the exact kernel of the missing-column map on \eqref{eq:fourterm}. These are respectively the input relations and the intrinsic output equations. Reconstruct the two families, clear denominators and use \eqref{eq:charform}; the resulting rational lower matrices are positive definite in all five blocks. As in Proposition~\ref{prop:char8}, this excludes all common zeros satisfying the missing-pattern relations, and conjugation covers every character.
\end{proof}

\begin{prop}[The initial six-colour exclusions]\label{prop:char6}
At $N=6$, the four-leg weights $\mathfrak C_{6,0},\mathfrak C_{6,2}$ give positive-definite forms after the missing-pattern penalty. The combination of $\mathfrak C_{6,4}$ and $\mathfrak E_{6,4}$ gives another such form. Therefore the characters $0,2,4,5,7$ vanish in the entire space $X_9$.
\end{prop}
\begin{proof}
Use all missing input rows and the fifty intrinsic endpoint tests. The resulting positive-definiteness calculations exclude $j=0,2,4$; conjugating the equations excludes $7,5$. The characters $j=1,3,6,8$ remain.
\end{proof}

Appendix~\ref{sec:arithmetic} identifies every integer-weight list. The next section supplies the additional equations for the last two six-point calculations.

\section{Closure at nine on six points}\label{sec:six}

Fix $N=6$. Agreement through eight has been proved. Proposition~\ref{prop:char6} says that the entire excess $X_9$ has no characters $0,\pm2,\pm4$. The surviving possibilities are $\pm1,\pm3$. This is sufficient to obtain new equations from a current-degree output.

\subsection{The single retained endpoint}
For words $A,B$ of length four, define
\begin{equation}\label{eq:V}
                     V(v)_{sAB^{\rm rev}}
                             =\sum_{|I|=4}v_{sAI}\overline{v_{sBI}} .
\end{equation}
The notation $|I|=4$ refers to four summed positions, not four distinct colours. Starting from $P_4(v,\overline{T_s}(v))$, its boundary is
$s\,A\,B^{\rm rev}\,s'$. The cyclic merge $M_{10,1}$ identifies $s,s'$ and puts the retained label first. Thus
\[
                            V(v)=M_{10,1}P_4(v,\overline{T_s}(v))\in F_9.
\]

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=.68cm,thick]
\draw[rounded corners,fill=black!3] (0,.4) rectangle (1.3,5.6);
\draw[rounded corners,fill=black!3] (4.7,.4) rectangle (6,5.6);
\node at (.65,3){$v$};\node at (5.35,3){$\overline v$};
\foreach \y/\a/\b in {4.9/a_4/b_4,3.8/a_3/b_3,2.7/a_2/b_2,1.6/a_1/b_1}{
\draw (-.7,\y)--(0,\y) (6,\y)--(6.7,\y);
\node[left] at (-.7,\y){$\a$};\node[right] at (6.7,\y){$\b$};}
\foreach \y/\i in {1.8/i_4,2.9/i_3,4/i_2,5.1/i_1}{
\draw (1.3,\y)--(4.7,\y);\node[above,font=\small] at (3,\y){$\i$};}
\draw (1.3,.8)--(4.7,.8) (3,.8)--(3,-.25);
\fill (3,.8) circle (1.5pt); \node[below] at (3,-.25){$s$};
\end{tikzpicture}
\caption{Boundary $s,a_1,a_2,a_3,a_4,b_4,b_3,b_2,b_1$ of the nine-output contraction. The four undotted labels are summed and the right factor is conjugated.}\label{fig:V}
\end{figure}

\begin{lemma}[Tests in excluded output characters]\label{lem:sixclosure}
Suppose $X_9$ has no characters $\pm h$. For a real tensor $t\in E_9$, put
\[
                         z_h(t)=\sum_{a=0}^8
                                       \cos(2\pi ha/9)T_{r^{-a}}t.
\]
Then, for every $v\in F_9$,
\begin{equation}\label{eq:sector}
                                  \langle z_h(t),V(v)\rangle=0 .
\end{equation}
\end{lemma}
\begin{proof}
The real cosine sum belongs to $E_9$ and is supported, as a rotation representation, on the character pair $\pm h$. Proposition~\ref{prop:coordinates} gives $E_9\perp U_9$. The character hypothesis gives orthogonality to $X_9$ as well, because rotation is unitary and its different eigenspaces are orthogonal. Hence $z_h(t)\perp F_9$. The construction above puts $V(v)$ in $F_9$, proving \eqref{eq:sector}.
\end{proof}
The test tensor is chosen from $E_9$ and is not required to belong to $F_9$. The orthogonality follows from the excluded output characters.

\subsection{Scalar-product weights}
To construct \eqref{eq:sector} from equality patterns, let $y(t)\in\rr^{307}$ satisfy all missing-pattern relations at $N=6$. On a realisable pattern,
\[
                              t[p]=\frac{m_py(t)}{\fall6{|p|}}.
\]
Since $t$ is real,
\begin{equation}\label{eq:cancel}
 \langle t,V(v)\rangle
    =\sum_{|p|\leq6}\fall6{|p|}\,t[p]V(v)[p]
    =\sum_{|p|\leq6}(m_py(t))\,V(v)[p].
\end{equation}
The falling factorial cancels, leaving the unscaled M\"obius row of the test tensor in the scalar measurement. The two input rows of $V$ remain scaled.

For each realisable output $p=sAB^{\rm rev}$, enumerate all $6^4$ words $I$. If the corresponding input patterns are $h,h'$, the term in $V(s_6v)$ uses
\[
                    \frac{s_6}{\fall6{|h|}}m_h,\qquad
                    \frac{s_6}{\fall6{|h'|}}m_{h'}.
\]
The cosine weights in \eqref{eq:sector}, and the factor $m_py(t)$ from \eqref{eq:cancel}, give a matrix for the scalar equation. As in the eight-output construction, the conjugate equation puts the conjugate on the left input. All matrices below use this convention.

\begin{prop}[The remaining six-colour characters]\label{prop:last6}
At $N=6$, after Proposition~\ref{prop:char6}, the characters $j=1,3$ and their partners also vanish. More precisely, the integer lists $\mathfrak S_j$, for $j=1,3$, specify linear combinations of:
\begin{enumerate}
\item a list of four-leg measurements;
\item a list of intrinsic eight-output measurements;
\item two frequency records $h=2,4$, each specifying an integer $307$-coordinate actual test tensor for the real equation and another for the imaginary equation in \eqref{eq:sector}.
\end{enumerate}
After positive denominator clearing, insertion of the real input basis fixed by $\overline{T_s}$ and the missing-pattern penalty, these combinations are positive definite. The row counts are
\begin{center}
\begin{tabular}{@{}crrr@{}}\toprule
Input $j$&Four-leg rows&Eight-output rows&Actual test tensors\\\midrule
1&61&17&4\\
3&59&20&4\\\bottomrule
\end{tabular}
\end{center}
\end{prop}
\begin{proof}
Proposition~\ref{prop:char6} excludes both output pairs $\pm2,\pm4$, so Lemma~\ref{lem:sixclosure} makes every newly added scalar equation necessary. Each selected tensor satisfies every missing-pattern relation, as checked directly by the supplementary program. The two real components may use different test tensors because each complex equation vanishes separately.

Reconstruct the matrices by the literal internal-index counts and \eqref{eq:cancel}. The exact real-form verification must bound both the error in the input ninth-root basis and the error in the output cosines. Appendix~\ref{sec:arithmetic} gives these two bounds separately and shows that the matrix actually checked is a lower bound for the exact form. The lower Schur-complement calculations give positive pivots in both cases; Appendix~\ref{sec:arithmetic} identifies the programs and weights. Thus no nonzero element of the real form satisfying the missing-pattern relations can satisfy the equations. Conjugating the real-data equations excludes characters $8,6$.
\end{proof}

All nine characters are now excluded. The dependency is:
\[
 \begin{gathered}
  \text{agreement through eight}
  \ \Longrightarrow\ \text{four-leg and eight-output equations}\\
  \Longrightarrow\ X_9^{\,0,\pm2,\pm4}=0
  \ \Longrightarrow\ \eqref{eq:sector}
  \ \Longrightarrow\ X_9^{\,\pm1,\pm3}=0 .
 \end{gathered}
\]

\subsection{A worked six-point calculation}\label{sec:worked6}
The weights $\mathfrak S_1$ in Proposition~\ref{prop:last6} combine all three types of measurement. The following calculation gives their intermediate quantities and an explicit positive lower bound.

\subsubsection{The candidate and its coordinates}
Suppose that agreement holds through eight and that the $j=1$ component of $X_9$ at $N=6$ is nonzero. Rotation and the conjugate-linear reflection preserve $X_9$, so Section~\ref{sec:coords} supplies a nonzero vector $v$ in this component with $\overline{T_s}(v)=v$. Put $y_q=\langle\xi_q,v\rangle$ for $q\in\HH_9$, in lexicographic order. There are $307$ entries. Extend $y$ by zero outside $\HH_9$ and write
\[
 R_6y=0,\qquad v[p]=\frac{m_py}{(6)_{\underline{|p|}}}\quad(|p|\leq6).
\]
There are $499$ missing equality patterns in $P(9)$; $274$ of their rows $m_p$ are nonzero. Let $R_6$ in this example contain these $274$ rows, in the construction order. Removing the zero rows changes neither the space of realisable moment vectors nor the penalty $R_6^{\mathsf T}R_6$.

The character convention is $y_{r^{-1}q}=\zeta_9y_q$, or $T_{r^{-1}}v=\zeta_9^{-1}v$. Let $Q=X+\ii Y$ be the exact $307\times33$ real-form basis of Section~\ref{sec:characters}, ordered by the least unused orbit representative. On paired orbits its columns are $f+\overline{T_s}(f),\ii(f-\overline{T_s}(f))$; on a self-reflected orbit it has the single column $f+\overline{T_s}(f)$. The length-three and length-one orbits do not contribute to this character. Completeness and independence show that
\[
                         y=Qz,\qquad z\in\rr^{33}\setminus\{0\}.
\]
In particular $R_6Qz=0$. A positive penalty for this equation permits the calculation to take place on the entire $33$-dimensional real form.

\subsubsection{The three necessary families}
The list $\mathfrak S_1$ supplies $61$ records $(p,w,a,b)$ for the forms
$a\Re Q_{p,w}(v)+b\Im Q_{p,w}(v)$. Each is zero by the four-leg reduced-operator identity. Its first record is
\[
              (p,w,a,b)=(\word{0101},\word{1202},-197986897,0).
\]
Here the observable connects $abab$ to $bcac$, with three distinct colours. Its trace uses the projection entry with the transpose convention of \eqref{eq:traceentry}. The properness condition concerns only linear neighbours.

There are also $17$ records $(r,a,b)$ for intrinsic functionals of $\overline{W(v)}$. For example, the first intrinsic functional at six colours is
\begin{align*}
 \ell_0(w)={}&w[\word{01021345}]-w[\word{01023145}]\\
             &-w[\word{01201345}]+w[\word{01203145}].
\end{align*}
All four patterns have six blocks, so every value is an entry on a realisable pattern. This functional is an integer combination of the four-term crossing tests and vanishes on $U_8$. The first endpoint record assigns to it real weight $43814965020$ and imaginary weight $100000000000$. Agreement through eight, and the fact that $U_8$ is spanned by real tensors, justify both equations.

Finally, for each $h=2,4$ the data specify two integer moment vectors $t_h^{\rm R},t_h^{\rm I}\in\rr^{307}$. Each satisfies $R_6t=0$, so each is the moment vector of a real tensor in $E_9$. Use the notation $t$ also for that tensor. Define
\[
 \mathcal T_h(t;v)=\langle z_h(t),\overline{V(v)}\rangle.
\]
The scalar is the conjugate of \eqref{eq:sector}, because $z_h(t)$ is real. It vanishes after Proposition~\ref{prop:char6}, which excludes the output pairs $\pm2,\pm4$ from the entire excess. Here $V(v)\in F_9$, and orthogonality to its excluded character pairs is supplied by Lemma~\ref{lem:sixclosure}. The selected tensors $t$ need not be fixed vectors.

Let $f(v)$ be the sum of the $61$ weighted real/imaginary four-leg measurements, the $17$ weighted real/imaginary endpoint measurements, and
\[
             \sum_{h=2,4}\bigl(\Re\mathcal T_h(t_h^{\rm R};v)
                              +\Im\mathcal T_h(t_h^{\rm I};v)\bigr).
\]
The integer vectors themselves contain the scalar weights of the last family. Every summand is a necessary zero, hence $f(v)=0$. 

\subsubsection{A literal entry of the last contraction}
Take the realisable output pattern
\[
              p=\word{010101202}=sAB^{\rm rev},
              \quad s=0,\quad A=1010,\quad B=2021.
\]
In the sum for $V(v)[p]$, consider the internal word $I=2012$. The left and right input words are $010102012$ and $020212012$, the latter having canonical pattern $010121021$. Write these canonical patterns as $h,h'$. They are the zero-based moment indices $2,14$ in $\HH_9$. Both have three blocks and their M\"obius rows are the corresponding coordinate rows. With $s_6=6!=720$,
\[
 (s_6v)[h]=6y_2,\qquad (s_6v)[h']=6y_{14},
 \qquad \frac{s_6}{(6)_{\underline3}}=6.
\]
The literal count among all $6^4$ internal words is one for this pair of input patterns. Its contribution to $\overline{V(s_6v)}[p]$ is therefore $36\overline{y_2}y_{14}$. This is one summand of the matrix entry, before collecting other outputs or internal patterns.

The scalar-product cancellation \eqref{eq:cancel} uses $m_pt$, not $t[p]$. At this output, the four selected test vectors give
\begin{center}
\begin{tabular}{@{}crr@{}}\toprule
$h$&$m_pt_h^{\rm R}$&$m_pt_h^{\rm I}$\\\midrule
2&4454415726&$-1075534635$\\
4&$-2806695902$&$-3269421097$\\\bottomrule
\end{tabular}
\end{center}
For example the zero-rotation term for $h=2$ in the real measurement contributes
\[
             36\cdot4454415726\,\overline{y_2}y_{14}
                 =160358966136\,\overline{y_2}y_{14}.
\]
The other eight rotations carry their cosine weights. In moment coordinates the implementation may rotate the test in the inverse direction; the cosine sum is unchanged by replacing the rotation index $a$ by $9-a$. 

\subsubsection{Clearing denominators and inserting the basis}
First combine separately the real and imaginary local weights. Their trace denominators in lowest terms are
\[
                 m_{\rm R}=500479,\qquad m_{\rm I}=1000958.
\]
The common positive denominator, including the endpoint scaling, is
\[
 d=\operatorname{lcm}(m_{\rm R},m_{\rm I},720)=360344880,
 \qquad d/720=500479.
\]
Thus a local numerator is multiplied by $d/m_{\rm R}$ or $d/m_{\rm I}$. An endpoint matrix constructed from $s_6v$ is multiplied by $d/s_6$. All three families then represent $ds_6$ times their unscaled equations. The displayed entry therefore receives the factor $500479$ at this stage.

Put $D=2^{100}$. To include the final cosine equations, multiply the first two families by $D$ and replace each $\cos(2\pi ha/9)$ by its integer approximation in units $1/D$. The resulting ambient real and imaginary matrices will be denoted $\widehat A_0,\widehat B_0$. Their exact counterparts use $D\cos(2\pi ha/9)$ in the last family. Define the positive integer
\[
 C=10^6\bigl(1+\max|\widehat A_0|+\max|\widehat B_0|\bigr),\qquad
 \widehat A=\widehat A_0+CR_6^{\mathsf T}R_6,\quad
 \widehat B=\widehat B_0.
\]
Use the same exact $C$ in the exact counterpart. The penalty vanishes on a candidate satisfying the missing-pattern relations. The resulting positive-definiteness calculation is on the ambient real form.

Let $\widehat X,\widehat Y$ be the integer approximations to $DX,DY$. The doubled symmetric integer matrix actually formed is
\begin{align*}
 K_0&=\widehat X^{\mathsf T}(\widehat A\widehat X+\widehat B\widehat Y)
       +\widehat Y^{\mathsf T}(\widehat A\widehat Y-\widehat B\widehat X),\\
 K&=K_0+K_0^{\mathsf T}.
\end{align*}
The sign in front of $\widehat B\widehat X$ implements the imaginary equations: $\Re(y^*(A-\ii B)y)=\Re(y^*Ay)+\Im(y^*By)$ for real $A,B$.

Define the exact real symmetric form matrix $H$ by
\[
 z^{\mathsf T}Hz=2f(v(Qz))+
       \frac{2C}{Dds_6}\|R_6Qz\|^2.
\]
Here $v(Qz)$ denotes the tensor constructed from the values on realisable patterns. These formulas define an ambient form for every $z$; its tensor has moment vector $Qz$ when the missing-pattern relations hold. If the approximations in $K$ are replaced by exact roots and cosines, its value is exactly
\[
                       K_{\rm exact}=\sigma H,
             \qquad \sigma=D^3ds_6>0.
\]
The scaling factors are collected below. Each row describes the quantity actually assembled before the next step.
\begin{center}\small
\begin{tabular}{@{}ll@{}}\toprule
Quantity or step&Positive scale\\\midrule
Input tensor $s_6v$&$s_6=720$\\
Common denominator&$d=360344880$\\
Quadratic endpoint matrices from $s_6v$&$d/s_6=500479$\\
Combined unscaled equations&$ds_6$\\
Output-cosine weights&$D=2^{100}$\\
Two input-basis factors&$D^2$\\
Exact doubled real form&$\sigma=D^3ds_6$\\\bottomrule
\end{tabular}
\end{center}
The sum with the transpose is already included in the definition of $H$, so it introduces no further factor into $\sigma$.

\subsubsection{The two errors and the exact positive lower bound}
For the input-basis error use $e=256$ and
\[
 M=\sum_{a,b}(|\widehat A_{ab}|+|\widehat B_{ab}|),\qquad
 \delta_{\rm in}=2M(4De+e^2).
\]
For the output-cosine error the sum-of-absolute-entries bound after the factors $d/s_6$ is
\[
                E=180247519579015012799512320,
                  \qquad\delta_{\rm out}=8D^2E.
\]
These are separate errors. The first changes the input basis while holding the approximate ambient matrix fixed; the second changes the output cosine weights while using the exact basis. The integer data satisfy
\[
              M<2^{206},\qquad
              \delta_{\rm in}<2^{317},\qquad
              \delta_{\rm out}<2^{291}.
\]
The exact values, rather than these convenient display bounds, define
\begin{equation}\label{eq:workedlower}
 L=K-33(\delta_{\rm in}+\delta_{\rm out})I_{33}.
\end{equation}
The row-sum error estimate of Appendix~\ref{sec:arithmetic} proves the matrix inequality
\[
                           \sigma H\succeq L.
\]
The supplementary data record the entire integer matrix $L$ and all $33$ rounded Schur pivots for the stronger assertion
\begin{equation}\label{eq:workedmargin}
                         L-\sigma I_{33}>0.
\end{equation}
They are all strictly positive. These exact integer assertions are checked after the positive scale $2^{24}$ in \eqref{eq:schur}. Equations~\eqref{eq:workedlower}--\eqref{eq:workedmargin} give the explicit rational lower bound
\[
                            H\succeq\frac{L}{\sigma}\succ I_{33}.
\]
The inequality is in the $z$ coordinates of the specified basis $Q$ and with the displayed normalisation of $H$; it is not a bound in the canonical tensor norm. The construction and the recorded entries are identified in Appendix~\ref{sec:arithmetic}; the supplementary worked-example program reconstructs them and checks equality with the record.

For the putative nonzero $z$, all necessary measurements vanish and $R_6Qz=0$. Hence $z^{\mathsf T}Hz=0$, whereas the displayed lower bound gives $z^{\mathsf T}Hz>\|z\|^2>0$. This contradiction excludes character $1$. Conjugating the real-data equations excludes its partner $8$. The weights $\mathfrak S_3$ give the same construction, with $59$ local records, $20$ endpoint records and four actual test tensors, on the $36$-dimensional real form; its exact positivity is the other assertion of Proposition~\ref{prop:last6}. 

\section{Agreement through nine and generation}\label{sec:conclusion}

\begin{proof}[Proof of Theorem~\ref{thm:extension}]
Start with $F_l=U_l$ for $l\leq6$. Section~\ref{sec:seven} proves $F_7=U_7$ at every $N\geq6$. Corollary~\ref{cor:eight} then proves $F_8=U_8$.

If $F_9\ne U_9$, choose a nonzero vector in $X_9$. Its lower annihilations and the reduced-operator identity are now justified by those already established degrees. Propositions~\ref{prop:tail9} and \ref{prop:boundary9} exclude $N\geq37$; Proposition~\ref{prop:collision} excludes $14\leq N\leq36$; Proposition~\ref{prop:fullfour} excludes $N=11,12,13$. Propositions~\ref{prop:char910}, \ref{prop:char8} and \ref{prop:char7} exclude $N=9,10,8,7$, respectively. At $N=6$, use Proposition~\ref{prop:char6} before Proposition~\ref{prop:last6}. This exhausts every integer $N\geq6$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
The moment-six theorem \cite[Theorem 7.10]{McC} supplies the hypothesis of Theorem~\ref{thm:extension} for every proper classical supergroup $S_N\lneq\GG\leq S_N^+$ with $N\geq6$. Equality of fixed spaces follows. Bending with the standard cups and caps identifies $\homc{\CC}{a}{b}$ with $\homc{\CC}{0}{a+b}$ and the corresponding non-crossing spaces; hence agreement of the fixed spaces gives the asserted equality of all Hom spaces with $a+b\leq9$. The dimensions of the fixed spaces are $C_k$ by non-crossing independence for $N\geq4$. The Haar averaging identity in Section~\ref{sec:haar} identifies the Haar projection with the orthogonal projection onto that space, proving both moment assertions.
\end{proof}

\begin{cor}[Maximality at moment level nine]\label{cor:generation}
For every $N$, the inclusion $S_N\leq S_N^+$ is maximal at moment level nine in the sense of \cite[Section 7]{McC}. For $N\geq4$, every $S_N\lneq\GG\leq S_N^+$ has the same Haar monomial moments as $S_N^+$ through degree nine.
\end{cor}
\begin{proof}
First suppose $N\geq6$ and take $\xi\in \homc{\PP}{0}{9}$. Form the Tannaka--Krein dual
\[
                                 \mathcal D=\langle\NC,\xi\rangle
\]
by adjoining $\xi$ to the non-crossing maps and closing under the Tannaka--Krein operations. It lies between $\NC$ and $\PP$. Reconstruction in the orthogonal setting, with the standard cup, is exactly the situation of \cite[Theorem 1.1]{Malacarne}; it produces a quantum subgroup
$S_N\leq\mathbb H\leq S_N^+$ with dual $\mathcal D$.

If $\mathcal D=\PP$, the vector generates the classical endpoint. Otherwise $\mathbb H$ is a strict supergroup of $S_N$, so Theorem~\ref{thm:A} gives
$\homc{\mathcal D}{0}{9}=\homc{\NC}{0}{9}$. In particular $\xi\in\homc{\NC}{0}{9}$, and hence $\mathcal D=\NC$. The two possibilities are precisely the generation formulation of maximality at moment level nine.

For $N=4,5$, the known full maximality results \cite{BB,Banica} give the same conclusion and the Haar statement. For $N\leq3$, Wang's equality $S_N^+=S_N$ leaves no intermediate and makes the generation alternative degenerate.
\end{proof}

\appendix
\section{Exact arithmetic and supplementary calculations}\label{sec:arithmetic}

The finite propositions above have three ingredients: a mathematically defined necessary equation, finite integer data selecting a combination or minor, and an exact assertion about the resulting matrix. This appendix records the arithmetic used for the last ingredient. The discovery of the integer weights is not part of their proof: a weight list is checked by reconstructing its matrix from the tensor definitions.

\subsection{Basis completeness and rank lifting}
The stable coordinate sets are generated exhaustively by restricted-growth words. Rotation orbit lengths give the dimension of every character space. At seven and eight the data store sparse coefficient arrays in a cyclotomic power basis. The verifier checks the rotation equation, and for real-form bases the $\overline{T_s}$ equation, before applying them. A nonzero minor after substitution of a primitive root in $\mathbb F_{1009}$ proves independence. Together with the orbit dimension count, independence proves completeness.

The prime $1009$ has multiplicative group of order $1008$, divisible by the root orders $4,7,8,9$ used in these checks. The code checks the order of the chosen root. If an algebraic integer matrix had all minors of a specified size zero in characteristic zero, their images under the ring map
$\mathbb Z[\zeta_n]\to\mathbb F_{1009}$ would also be zero. Thus a nonzero reduced minor is a proof of the required lower bound on rank. The augmented exceptional matrices in Section~\ref{sec:eight} are used only through such a nonzero minor.

At nine, the orbit construction in Section~\ref{sec:characters} proves the basis theorem over $\mathbb C$. The additional audit independently enumerates the orbits and checks the character equation and ranks $37,33,33,36,33$ after substituting a primitive ninth root in $\mathbb F_{1009}$ (and a square root of $-1$). It also checks the real/imaginary reflection identities of the integer approximations. A cyclotomic power table is checked separately, but the character and rank test is a finite-field test, not a full symbolic verification over $\mathbb Q(\zeta_9)$. The partition and M\"obius enumeration is separate from the principal builder.

\subsection{Polynomial reconstruction and signs}
Every quadratic row at degrees seven and eight is built by the explicit finite sum \eqref{eq:rowconstruction}. Its factors are falling-factorial polynomials and integer M\"obius coefficients; the chosen basis adds coefficients in $\mathbb Z[\zeta_n]$. Thus the row is a polynomial over that ring, not an interpolation of numerical samples.

A determinant in the parameter $x$ has degree at most the sum of its column degrees. A leading block of size $r$ also has the conservative bound $r$ times its maximum entry degree. To calculate one cyclotomic component, first regard $z$ as an independent variable. If each entry has $z$-degree at most $m-1$, a determinant of size $d$ has degree at most $d(m-1)$ in $z$. Its values at the integers $0,\ldots,d(m-1)$ therefore determine it by Lagrange interpolation. Reducing the resulting polynomial modulo $\Phi_n$ gives the desired component. The routine \alg{determinant_component} carries out these operations with integers and checks that every division has zero remainder.

For a polynomial $f(x)$ of known degree bound $D$, the exact values at $b,\ldots,b+D$ determine its forward differences. Equation~\eqref{eq:newton} then proves a sign at every integer $x\geq b$ from the signs of those differences. Positivity on the smaller integers is checked separately. For the degree-eight forms, the data attach a specific constant combination to each of those integers; \alg{coverage.check_coverage} checks exact coverage with no duplicated or omitted parameter.

Leading minors are calculated by fraction-free elimination with exact divisions. Positive leading minors establish positivity by Sylvester's criterion. The larger rational forms instead use the lower Schur-complement procedure \eqref{eq:schur}; its rounding direction was proved in Proposition~\ref{prop:collision}.

\subsection{The ninth roots at the specified embedding}
The character forms at nine use the actual embedding $\zeta_9=\exp(2\pi\ii/9)$. Put $D=2^{100}$. Its cosine $c$ is the unique root in $[3/4,4/5]$ of
\[
                               8c^3-6c+1=0.
\]
The polynomial is strictly increasing on that interval. Integer bisection gives consecutive integers $a,a+1$ with
\[
 8a^3-6aD^2+D^3<0<
                    8(a+1)^3-6(a+1)D^2+D^3.
\]
Thus $a/D<c<(a+1)/D$. An integer square root of $D^2-a^2$ supplies a rational approximation to the positive sine. Repeated multiplication, with integer flooring, constructs nine pairs representing the powers of $\zeta_9$.

The assertion used by the verifier is that each complex root approximation, in units of $1/D$, has error at most $128/D$. The audit proves this by rational interval multiplication: it starts from the cosine bracket and rigorous positive-square-root brackets, propagates all nine powers, and checks a stronger $L^1$ error bound of $128$ in scaled integer coordinates. Thus no floating-point estimate of a trigonometric function enters a sign decision.

Each exact real-basis entry is a sum of two unit-modulus terms, so its modulus is at most two. The approximate entry has complex error at most $e/D$, with $e=256$. Suppose the cleared real and imaginary equation matrices are $A,B$, and set
\[
                            M=\sum_{a,b}(|A_{ab}|+|B_{ab}|).
\]
Replacing the true basis by its integer approximation changes an entry of the doubled form by at most
\begin{equation}\label{eq:basiserror}
                          \delta_0=2M(4De+e^2)
\end{equation}
in the integer scale of the form. To see the factors, a product of two basis entries changes by at most
$2De+2De+e^2$ after multiplication by $D^2$; summing the absolute matrix coefficients gives $M$, and symmetrising gives the factor two.

A real symmetric $d\times d$ error matrix whose entries have absolute value at most $\delta$ has operator norm at most $d\delta$, by the maximum absolute row sum. The verifier therefore subtracts $d\delta I_d$ from the approximate doubled matrix before testing positivity. This proves positivity of the exact matrix at the intended embedding, rather than at an arbitrary algebraic conjugate.

\subsection{The additional output error at six points}
In the final six-point tests the output cosines also use the root approximations. Let $u_h$ be the integer input rows for $s_6v$. For a physical output pattern $p$, its internal-index count gives an integer matrix with sum of absolute entries bounded by
\[
                       b_p=\sum_{h,h'}n_{p;h,h'}\|u_h\|_1\|u_{h'}\|_1.
\]
For a selected physical test vector $t$ and frequency $h=2,4$, the error of its scaled cosine coefficient is bounded by
\[
                         128\sum_{a=0}^8|m_p\,y(T_{r^{-a}}t)|.
\]
Multiply by $b_p$ and sum over $p$, both frequencies and the two real components, including their positive denominator factors. The resulting integer $E$ bounds the sum of absolute matrix-entry errors in the output measurements. This is the bound returned by \alg{sector_tests.measurement}.

The estimate of this second error uses the \emph{exact} input basis, whose entries have modulus at most two. The doubled form therefore has additional entry error at most $8D^2E$. Splitting the comparison into the input-basis change for the approximate matrix and the output-matrix change on the exact basis gives the full bound
\begin{equation}\label{eq:fullerror}
                              \delta=\delta_0+8D^2E.
\end{equation}
Again the verifier subtracts $d\delta I_d$. The positive missing-pattern penalty is a chosen exact matrix, identical on both sides of this comparison and zero on physical inputs. Its entries are included in $M$.

The lower matrix checked at the final two calls consequently controls both appearances of ninth roots. Omitting the output error would not certify the scalar tests of Section~\ref{sec:six}.

\subsection{Integer widths and positive factors}
Most arrays use arbitrary-precision Python integers or rational numbers. The bounded machine-integer operations are as follows.
\begin{enumerate}
\item Cyclotomic power tables have coefficients $0,1,-1$ at the orders used. Sparse basis entries and their indices are checked before insertion. If $C$ is the largest absolute coefficient in the power table, the bound
\[
                         m\,\max|Q_{ab}|\,C<2^{63}-1
\]
is checked before the phase-matrix multiplication.
\item Before multiplying the M\"obius inversion matrix by a stored basis, the verifier checks
\[
|\HH_k|\max|\mu|\max|Q|<2^{63}-1.
\] Before grouped quadratic products, write $E$ for the number of extension records, $L$ for the largest absolute input basis value, and $C$ for the largest absolute cyclotomic multiplication coefficient. The bound
\[
                              2EL^2m^2C<2^{63}-1
\]
is checked. This bounds partial signed sums as well as final entries.
\item The collision tables check
$2k\,(\text{number of rows})\,(\max|\mu|)^2<2^{63}-1$
before accumulating outer products.
\item The endpoint quotient kernel is first computed over $\mathbb Q$ with arbitrary integers. Its denominator-cleared entries satisfy a checked bound
$70\max|K_{ab}|<2^{62}$ before conversion and multiplication by the $0,\pm1$ test array. The input rows use the bound $(9!)^2<2^{63}$ in the only parameters where they occur, $N=6,7,8$. Later weighted outer products use arbitrary integers.
\item Finite-field elimination keeps entries reduced modulo $1009$; each multiplication and subtraction is bounded by $1009^2+1009$. The other machine arrays store indices or counts in finite lists, not unbounded polynomial coefficients.
\end{enumerate}
Positive scaling is also part of the proof. In the stable range $\fall Nk>0$; at exceptional parameters the contraction scale is $c_{k,n}^2>0$. Four-leg and endpoint forms are matched using $s_N>0$ and positive least common denominators. Kernel-column denominators are cleared positively. Symmetrisation doubles the real quadratic form. The lower Schur calculation multiplies by $2^{24}>0$, and the root scale is $D>0$. None of these operations reverses a sign or changes a zero set on physical inputs.

\subsection{The coefficient lists and their matrices}
The notation used in the proofs identifies finite data with specified mathematical meanings. $Q_{k,j}$ is a character basis; $\mathfrak G_j$ is a polynomial and finite-initial-range eighth-degree list of positive-form coefficients; $\mathfrak G_{N,j}$ is its exceptional physical-space counterpart. $\mathfrak L_N$ is the full-space four-leg weight list at $N=11,12,13$. $\mathfrak C_{N,j}$ and $\mathfrak E_{N,j}$ select four-leg and intrinsic endpoint equations at nine. Finally $\mathfrak S_j$ includes the two excluded-output frequencies for $N=6$.

A slash in a label such as \alg{7/0} belongs to one JSON key. For example, the \alg{bases} object in \alg{certificates.json} has the key \alg{7/0}. The implementations are, respectively, the keys \alg{bases/k/j}, \alg{uniform/j} and \alg{small/N/j} of \alg{certificates.json}; the key \alg{N} of \alg{four_leg_weights.json}; the keys \alg{N/j} of \alg{nine_character_weights.json} and \alg{nine_endpoint_weights.json}; and the key \alg{j} of \alg{remaining_six.json}. The last key has fields \alg{local}, \alg{ends}, \alg{vectors}, with the meanings given in Section~\ref{sec:worked6}. Every list is part of the versioned supplement \cite{Supplement}.

The worked six-point matrix is reconstructed by \alg{six_point_example.py}. Its record \alg{six_point_example.json} gives the exact $33\times33$ lower matrix $L$, its scale $\sigma$, both error bounds, the literal-entry calculation and all $33$ positive pivots for $L-\sigma I$. The checker compares the reconstructed record entry by entry with that file. This is an additional interface and margin check of $\mathfrak S_1$, using the principal matrix constructors; it is not an independent implementation of the entire proof.

\subsection{Mathematics-to-code correspondence}
The following table locates the actual matrix constructors and assertions. File paths in the table are relative to the repository's \alg{supplement/} directory. The detailed correspondence and row ordering are supplied in \alg{docs/mathematical_code_correspondence.md}; the complete coverage ledger is \alg{docs/coverage.md}. These two documentation paths are relative to the repository root in the published release \cite{Supplement}.
\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.18\textwidth}>{\raggedright\arraybackslash}p{.37\textwidth}>{\raggedright\arraybackslash}p{.40\textwidth}@{}}
\toprule
Mathematical stage&Matrix construction and data&Exact assertion and coverage\\\midrule\endhead
Coordinates and bases&
\alg{partition_forms.read_basis}; \alg{certificates.json/bases}&
Rotation, real structure, dimension and independence for $7/0,7/1,8/0,8/1,8/2,8/4$.\\[4pt]
Seven-point equations&
\alg{build_forms('seven',...)}; \alg{worked_example.py}; \alg{verify.check_seven_six}&
Positive identity, primitive minor for all $N\geq7$, and physical specialisation at $N=6$.\\[4pt]
Eight, nontrivial&
\alg{build_forms('fusion',...)}; keys \alg{odd_minor}, \alg{uniform/2}, \alg{uniform/4}&
Full primitive minor and positive even forms for every $N\geq8$.\\[4pt]
Eight, fixed&
Modes \alg{fusion}, \alg{square}, \alg{tips}; key \alg{uniform/0}&
After nontrivial exclusions, positive $14$-dimensional form for every $N\geq8$.\\[4pt]
Eight, exceptional&
\alg{verify.ambiguities}, \alg{kernel}, \alg{local_coefficient}; keys \alg{small/N/j}&
All $N=6,7$; odd augmented rank, and positive forms for $j=2,4,0$ in that dependency order.\\[4pt]
Nine, collisions&
\alg{nine_collisions.gram_tables}, \alg{collision_bound}&
All $307$ lower Schur pivots for each $N=14,\ldots,36$.\\[4pt]
Four-leg projection&
\alg{four_legs.projection_column}, \alg{traces}&
All seven kernel conditions on all five proper columns, at each $N=6,\ldots,13$.\\[4pt]
Nine, full four-leg&
\alg{four_legs.local_matrix}, \alg{verify_parameter}; \alg{four_leg_weights.json}&
Positive $307$-dimensional forms for $N=11,12,13$.\\[4pt]
Nine, characters&
\alg{nine_characters.check}; \alg{nine_character_weights.json}&
All representative blocks for $N=7,8,9,10$, and $j=0,2,4$ at $N=6$.\\[4pt]
Eight-output tests&
\alg{endpoint_forms.crossing_tests}, \alg{endpoint_matrix}; \alg{nine_endpoint_weights.json}&
Intrinsic test bases at $N=6,7,8$; combined character positivity at the specified eight keys.\\[4pt]
Final six-point step&
\alg{sector_tests.measurement}; \alg{remaining_six.json}&
Physical test tensors, both root errors, positive forms at $j=1,3$ after output pairs $\pm2,\pm4$ are excluded.\\[4pt]
Worked six-point margin&
\alg{six_point_example.py}; \alg{six_point_example.json}&
Reconstruction of $L$, both error bounds, and all $33$ positive pivots for $L-\sigma I$ in Section~\ref{sec:worked6}.\\[4pt]
Single-orbit result&
\alg{higher_moments.inspect}&
All $106$ degree-nine orbit/character-order cases in Appendix~\ref{sec:orbits}.\\[4pt]
Interface checks&
\alg{direct_check.py}, \alg{direct_nine.py}, \alg{audit_additional.py}, \alg{audit_revision.py}, \alg{six_point_example.py}&
Literal contractions, counting, exact boundary fractions, root enclosures, bases and the worked quotient example.\\
\bottomrule
\end{longtable}
\normalsize

\section{A necessary equation on a single orbit}\label{sec:orbits}
There is a small test at degree nine which applies down to $N=k$. Let $F$ be the flip of the first two slots, acting as an ordinary matrix on $H^{\otimes k}$. The two-leg case of Lemma~\ref{lem:reduced} gives, for every first new vector $v$ at $k=9$,
\begin{equation}
      (N^2-3N+1)\langle v,Fv\rangle+\|v\|^2=0.\label{eq:flip}
\end{equation}
Indeed $\tr(FP_2)$ is the symmetric dimension of $W_2$ minus its skew dimension, which is $-1$. Taking the trace of the reduced-operator identity against $F$ gives the stated equation.

\begin{prop}\label{prop:sparse}
Let $k=9$ and $N\ge k$. At a first new moment there is no nonzero $v\in F_k\ominus U_k$ for which $\{q:y_q(v)\ne0\}$ lies within a single rotation orbit of $\HH_k$.
\end{prop}
\begin{proof}
If such a vector existed, Fourier projection would supply an eigenvector supported in the same orbit. On an orbit $q,r^{-1}q,\ldots,r^{-(l-1)}q$ it has entries proportional to $1,z,\ldots,z^{l-1}$, $z^l=1$. Thus every permissible character gives a single line to test. To evaluate \eqref{eq:flip}, set
\[
 h_N(q,s)=\sum_{p\preceq q,s}
      \frac{\fall Nk}{\fall N{|p|}}\,\mu(p,q)\mu(p,s).
\]
This is the Gram matrix of the $y$-coordinate basis multiplied by $\fall Nk$. If $\tau$ exchanges positions 1 and 2 of a partition, the similarly scaled matrix in \eqref{eq:flip} has entries
\[
       h_N(q,s)+(N^2-3N+1)h_N(q,\tau s).
\]
The same formula holds when $\tau s$ lies outside $\HH_k$, by permuting the full lattice in the word-value sum. Evaluate on the orbit line and reduce powers of $z$ modulo the cyclotomic polynomial of its order. A nonzero field component is enough. For each line the function \alg{higher_moments.nonnegative_roots} proves that its components have no simultaneous integer root $x=N-k\ge0$ by \eqref{eq:newton} and a finite check. Conjugate primitive roots of a given order are covered by the same field computation.
\begin{center}
\begin{tabular}{@{}clrr@{}}\toprule
$k$ & order of $z$ and number of orbit lines tested per order & total & largest tail start $x$\\\midrule
9 &$1:37,\ 3:36,\ 9:33$&106&16\\
\bottomrule
\end{tabular}
\end{center}
For example at nine the fixed partition $q=\word{012012012}$ gives
\[
      21560+33776x+19806x^2+5702x^3+864x^4+66x^5+2x^6 .
\]
This polynomial is positive throughout the stable range, so the corresponding orbit line fails \eqref{eq:flip}.
\end{proof}

The support in Proposition~\ref{prop:sparse} is support in the dual coordinates $y_q=\langle\xi_q,v\rangle$. It can differ from support in the ordinary partition coefficients and from support in the physical tensor entries.

\section{The versioned supplement and execution record}\label{sec:record}

The computational supplement \cite{Supplement} is publicly available in the repository
\begin{center}
\url{https://github.com/JPMcCarthy101/moment-nine-maximality}.
\end{center}
Release \alg{v1.0.0}, published on 9 December 2026, is at
\begin{center}
\url{https://github.com/JPMcCarthy101/moment-nine-maximality/releases/tag/v1.0.0}.
\end{center}
The release tag points to the commit
\begin{center}\small\ttfamily
\href{https://github.com/JPMcCarthy101/moment-nine-maximality/tree/1b22a0f5621ce63c1e87202d3b93e3a8a6352d80}{1b22a0f5621ce63c1e87202d3b93e3a8a6352d80}
\end{center}
The tag, full commit and source/data digest identify the cited release separately from subsequent repository changes.

The manuscript and documentation revision is \alg{moment-nine-2026.12.09-r5}. The programs, data and their computational version remain unchanged at \alg{moment-nine-2026.12.08-r4}. Their SHA-256 identity is
\begin{center}\small\ttfamily
4fbd4ab448247070b429896a28f9ca67\\
097d31f9dbd34fd2f6bd040f208be734
\end{center}
where the line break is typographical. The manifest rule is SHA-256 of the UTF-8 compact sorted-key JSON mapping from relative file paths to their SHA-256 digests. It covers the twenty-five core computational source/data files, including the proof programs, integer-data JSON, requirements text and computational version file. The mapping is supplied in \alg{records/historical-r4/source_data_manifest.json} and with the fresh execution record. Repository documentation, editorial checks and workflow files have their own repository identity; they are outside this core digest.

\subsection{The historical execution and fresh local reproduction}
The original computational source and data were archived, extracted into a clean directory, and executed without undisclosed caches or files. The recorded run began at 11:39:14 UTC on 8 December 2026 and finished at 11:44:22 UTC. The tested environment was Python 3.12.16, NumPy 2.3.5, Linux 6.18.64, x86-64, with assertions enabled and a single BLAS thread. The sum of stage wall times was $307.382$ seconds. The largest measured child-process resident set was $340976$ KiB (approximately $333.0$ MiB).

\begin{center}\small
\begin{tabular}{@{}lrr@{}}\toprule
Stage&Seconds&Exit status\\\midrule
\alg{coverage.py}&0.045&0\\
\alg{verify.py}&18.598&0\\
\alg{direct_check.py}&8.259&0\\
\alg{worked_example.py}&0.215&0\\
\alg{direct_nine.py}&2.723&0\\
\alg{higher_moments.py}&0.202&0\\
\alg{nine_collisions.py}&52.985&0\\
\alg{four_legs.py}&20.629&0\\
\alg{nine_characters.py}&152.693&0\\
\alg{audit_additional.py}&6.101&0\\
\alg{audit_revision.py}&17.621&0\\
\alg{six_point_example.py}&27.312&0\\
\bottomrule
\end{tabular}
\end{center}
The public directory \alg{records/historical-r4/} contains the twelve unchanged stage logs, the source/data manifest and \alg{summary.json}. The last file is an explicitly derived historical summary, not the original execution receipt; it identifies that receipt by its hash. The commands in the summary are portable equivalents of the original commands. All twelve stages completed successfully on the identified inputs, including the worked six-point lower bound.

A fresh local reproduction from a clean extraction of the prepared repository completed all twelve stages successfully on 9 December 2026, from 07:17:54 to 07:22:45 UTC. Its measured stage times total $291.486$ seconds, and its largest recorded child-process resident set is $343980$ KiB (approximately $335.9$ MiB). The receipt \alg{records/repository-preparation/verification/execution.json} records the actual invocations, environment, working directories, times, exit statuses, resource measurements and log hashes; the same directory contains all twelve stage logs and its source/data manifest. This is a second complete local execution of the unchanged computational inputs.

The notation and scaling checks associated with the r5 exposition are recorded separately in \alg{records/editorial-r5/editorial_execution.json} and \alg{records/editorial-r5/editorial_checks.log}. Those editorial checks are distinct from both complete computational runs.

\subsection{Hosted executions and reproduction}
Two GitHub Actions executions subsequently completed successfully on 9 December 2026. The first is
\href{https://github.com/JPMcCarthy101/moment-nine-maximality/actions/runs/48297006270}{run \alg{48297006270}}, on commit
\begin{center}\small\ttfamily
02e0259bf9d75f89978b91c45a9e795455d4e90c
\end{center}
Its outcome is recorded in \alg{records/github-actions/first_success.json}. The final hosted execution is
\href{https://github.com/JPMcCarthy101/moment-nine-maximality/actions/runs/48300021621}{run \alg{48300021621}}, on the exact release commit displayed above. The linked run pages identify their commits and successful completion. The first hosted receipt concerns the first run only; the final run is identified by its own run number and release commit. The full logs of the \href{https://github.com/JPMcCarthy101/moment-nine-maximality/actions/runs/48297006270/job/148279008099}{first job} and the \href{https://github.com/JPMcCarthy101/moment-nine-maximality/actions/runs/48300021621/job/148289511836}{final job} each record all twelve stages completing with exit status zero and a final driver pass, on the unchanged source/data identity displayed above.

From the repository root, the complete computational reproduction command is
\begin{verbatim}
python supplement/reproduce.py --output-dir verification/new_run
\end{verbatim}
The compatibility entry point \alg{supplement/check_all.py} invokes the same complete driver. Run without \alg{-O}: the driver and principal components reject disabled assertions. Only Python and NumPy are required; verification uses no network service and no optimisation solver. The guide \alg{docs/reproducibility.md} gives environment setup, the integrity and editorial checks, the tested dependency versions, the twelve-stage command and the interpretation of its records. Each new execution writes its own receipt, source/data manifest and complete stage logs.

The files \alg{docs/coverage.md} and \alg{docs/mathematical_code_correspondence.md} give the parameter coverage and the correspondence between mathematical statements and program assertions. The proof programs and their data are in \alg{supplement/}. The release applies MIT terms to project software, CC0~1.0 to numerical data and CC~BY~4.0 to project documentation, within the rights controlled by the releaser. The public computational repository excludes the manuscript and its third-party partition macros.

\subsection{Scope and interpretation of the checks}
The principal programs reconstruct the finite matrices from the definitions and the supplied integer weights. Their interface checks include literal tensor sums for $L,G,S,B$, a complex four-leg measurement, both endpoint contractions, both partition-lattice inversions, the exceptional physical quotient, four-leg projections and traces, the counting boundary, and the root enclosures. The additional six-point check reconstructs the matrix and all positive pivots recorded for \eqref{eq:workedmargin}. These checks are described in Appendix~\ref{sec:arithmetic}; they are not an independent second implementation of every calculation.

The historical r4 logs, the r5 editorial checks, the fresh local reproduction and the two hosted executions are separate evidence. Each execution concerns its recorded inputs and environment. Earlier additional calculations do not enlarge the scope of the statements in this paper. The unchanged core digest connects the cited release to the computational source and data used for the finite assertions.

\subsection{Production and verification statement}
This investigation was wholly produced by ChatGPT (OpenAI) under the prompting and direction of J.P. McCarthy. The new mathematical developments, programs, computations, checking and manuscript were AI-generated. McCarthy supplied the problem, starting context, references, conventions and editorial feedback. The contributor did not write the manuscript, has not independently verified the new mathematical arguments or computations, and does not claim to understand the entire proof. The moment-six theorem in \cite{McC} is a cited input from the earlier work.

The successful executions provide computational evidence for the specified finite assertions under the implemented constructions. They do not independently establish the full theorem or its mathematical interfaces. No indispensable unresolved step was identified in the AI checking; no independent human or formal verification of this paper is claimed. The r5 notation and exposition changes preserve the r4 code/data identity. Their correspondence and the additional editorial checks remain distinct from the execution logs.

The work is a non-peer-reviewed experimental mathematical contribution intended for Hexagon.

\end{document}